\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{tikz}
\definecolor{ink}{HTML}{1F2937}
\definecolor{floorc}{HTML}{0D9488}
\definecolor{roofc}{HTML}{7C3AED}
\definecolor{cutc}{HTML}{F4B942}
\definecolor{pocketc}{HTML}{FB7185}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\hypersetup{pdftitle={When Do Triangulations Attain the Minimum Flip Distance?},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{observation}[theorem]{Observation}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}

\newenvironment{proofcand}[1][Proof]{\begin{proof}[#1]}{\end{proof}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\aff}{\operatorname{aff}}
\newcommand{\Cat}{\operatorname{Cat}}
\newcommand{\lo}{T^{-}}
\newcommand{\up}{T^{+}}

\title{When Do Triangulations Attain the Minimum Flip Distance?}
\author{Adam Guetz\thanks{Learned Response Labs;
\texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process''
for authorship and review status.}}
\date{December 15, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $T$ and $T'$ be triangulations of the same $n$ points in convex and general position in $\R^{k-1}$, $k\ge3$, that
share no cell and no interior ridge. Their bistellar flip distance is at least $n-k$, the dimension of the secondary
polytope, and we show that equality holds exactly when $T$ and $T'$, glued along their common boundary, form the
boundary of a stacked $k$-ball. The argument follows the history of a flip path: taken in a suitable order, each flip
after the first brings in at most one new point, and at equality the flips stack one simplex at a time. Applied to a
generic lift of the points to $\R^k$, this says that the floor and the roof, the triangulations given by the lower and
upper hulls, are exactly $n-k$ flips apart if and only if the lifted polytope is stacked. By a classical result this
is also when the polytope can be cut into $n-k$ simplices, and some sequence of recursive hyperplane splits of the lifted
point cloud gives that cutting. On the cyclic polytope $C(n,3)$, $n\ge5$, the ordered pairs sharing no cell or interior ridge at this minimal distance number
$\binom{2m}{m}$, $m=n-4$, through an explicit bijection with the vertices of the cyclohedron; for convex polygons the
criterion is a statement about rotation distance.
\end{abstract}

\section{Introduction}\label{sec:intro}

\begin{theoremA}[Minimal flip distance; Theorem~\ref{thm:B}]
Let $y$ be $n$ points in convex and general position in $\R^{k-1}$, $k\ge 3$. Let $T,T'$ be triangulations of
$\conv(y)$ that share no cell and no interior ridge. Then the flip distance satisfies $d(T,T')\ge n-k$.
Equality holds if and only if $T\cup T'$, glued along $\partial\conv(y)$, is the boundary of a stacked $k$-ball.
\end{theoremA}

The bound $n-k$ is the dimension of the secondary polytope of $y$ \cite{GKZ94,BilleraSturmfels92}. For $k=3$,
Theorem~A says: two triangulations of a convex $n$-gon, $n\ge4$, with no common diagonal are at flip distance exactly
$n-3$ iff their union is a planar $3$-tree. This can also be read from Lemmas~3 and~5 of Sleator, Tarjan and
Thurston \cite{STT88} (Section~\ref{sec:k3}).

\subsection{How the proof goes}
Follow a flip path from $T$ to $T'$ and record each cell for as long as it is present. A cell can disappear and
reappear, so the unit of record is an \emph{occurrence}: a maximal time interval during which a cell is present. A
flip along a circuit $Z$ ends the occurrences of the cells of one side of $Z$ and starts those of the other side.
Gluing the flips along the occurrences that one of them starts and another ends gives the \emph{history complex}, with
one $k$-simplex for each flip, on the $k+1$ points of its circuit (Section~\ref{sec:flip}; Figure~\ref{fig:flips}
shows two examples).
\begin{itemize}[leftmargin=2em]
\item \emph{Connectivity bounds the new points.} Because $T$ and $T'$ share no interior ridge, the history complex is
  connected (Lemma~\ref{lem:connected}): if the flips fell into two groups that never touch each other's
  occurrences, an interior ridge of $T$ on the boundary between the regions the two groups work in would survive
  to the end, and $T'$ would share it. Taken in breadth-first order, each flip after the first shares an occurrence,
  hence $k$ points, with an earlier one, so it brings in at most one new point. All $n$ points must appear, so there
  are at least $n-k$ flips.
\item \emph{Equality forces stacking.} With exactly $n-k$ flips, every flip after the first brings in exactly one
  new point and meets the earlier flips in a single occurrence. The flips stack one simplex at a time, and the
  stacked ball they build has boundary $T\cup T'$.
\item \emph{The converse.} Cells from the two sides of a circuit never lie in one triangulation
  (Lemma~\ref{lem:sides}). So the circuit of a leaf of a stacked ball is a flip available in $T$ or in $T'$, and
  removing the leaf reduces $n$ by one.
\end{itemize}

Several neighbouring facts are in print:
\begin{itemize}[leftmargin=2em]
\item on a flip path between triangulations of an $n$-gon with no common diagonal, the number of flips is $n-3$ plus
  the number of diagonal \emph{occurrences} that are created and later destroyed (each flip creates one occurrence
  and destroys one, and all $n-3$ diagonals of the start are destroyed); compare \cite[Lemma~2.2]{Wang24}. Counting
  occurrences matters: in a quadrilateral the path $13\to24\to13\to24$ has three flips and no diagonal outside its
  two ends;
\item pairs whose distance equals the number of non-common diagonals are recognized in linear time by greedily
  flipping diagonals whose flip creates a target diagonal \cite[Lemma~5]{LiXia25};
\item the distance to a fan is $d(T,f_i)=n-1-\deg_T(i)$ \cite{HurtadoNoy99,Pournin19}.
\end{itemize}
We did not find the characterization by stackedness stated. For $k=3$ the ball of \cite[Lemma~5]{STT88} has been
studied as the blow-up triangulation of a flip sequence \cite{PourninWang}. The history complex replaces it in
every dimension.

\begin{figure}[t]
\centering
\input{figures/fig_lifts}
\caption{Two lifts of the hexagon $y$ with vertices $(1,0),(\frac12,1),(-\frac12,1),(-1,0),(-\frac12,-1),
(\frac12,-1)$. (a)~Heights $w=(2,4,1,1,3,4)$. Left: the lift $P$, with the edges of the lower hull in teal, of the
upper hull in violet and of both in black; hidden edges are dashed. Middle: the floor $\lo(w)$ and the roof
$\up(w)$, which share no diagonal. Right: $\lo(w)$ inside the hexagon and $\up(w)$ outside, glued along the
boundary into the sphere $\partial P$. It is stacked: deleting the vertices $3$ and then $4$, each of degree $3$,
leaves $K_4$. (b)~Heights $w=(1,3,1,4,1,5)$: $\partial P$ is an octahedron, which has no vertex of degree~$3$.}
\label{fig:lifts}
\end{figure}

\subsection{The floor and the roof}
The motivating application is a bisection of point clouds. A point $M$ of the totally positive
Grassmannian $\mathrm{Gr}_{>0}(k,n)$ can be drawn as a cloud of $n$ points in $\R^k$: the columns of a representing
matrix. Because all maximal minors are positive, the columns lie in an open half-space, and their directions are
cyclically ordered. For $k=3$ they form a convex polygon in an affine chart \cite{Sturmfels88,Postnikov06}. A natural
way to decompose such a cloud is a recursive hyperplane bisection:
\begin{itemize}[leftmargin=2em]
\item choose $k$ of the points;
\item cut the cloud by the affine hyperplane they span, keeping the $k$ points on both sides;
\item repeat inside each side, until every cell has $k+1$ points.
\end{itemize}
The tests the procedure performs are the signs of the maximal minors of the $(k+1)\times n$ matrix
$\left[\begin{smallmatrix}1\\ M\end{smallmatrix}\right]$. By Laplace expansion these are alternating sums of
Plücker coordinates of $M$, so the procedure is intrinsic to the point of the Grassmannian, up to the choice of
representative on the torus orbit. Whenever every cell ends with $k+1$ points, the output consists of $n-k$ simplices
glued along a tree, and every point is a vertex: it is a stacked ball (Section~\ref{sec:bisection}). It fills the
convex hull only in special configurations.

Writing the columns as $x_i=\lambda_i(y_i,1)$ with $\lambda_i>0$ turns the cloud into a lifted configuration.
The $y_i\in\R^{k-1}$ are in convex and general position, with the alternating oriented matroid, that is, the
combinatorics of the cyclic polytope $C(n,k-1)$. The heights are $w_i=1/\lambda_i$, and the order type of the
column cloud is that of the lift $\hat y_i=(y_i,w_i)$ (Lemma~\ref{lem:native}).

So the question becomes one about lifts. Assume $n\ge k+1$. Let $P=\conv(\hat y)$, and let $\lo(w)$ and $\up(w)$, the \emph{floor}
and the \emph{roof}, be the regular triangulations of $\conv(y)$ given by the lower and upper hull of the lift. For
generic heights they share no cell and no interior ridge, and they glue to $\partial P$
(Lemma~\ref{lem:lift-admissible}), so Theorem~A applies to them. When can $P$ be cut into $n-k$ simplices, and how
is that visible in the floor and the roof?

\begin{theoremB}[Floor and roof; Theorem~\ref{thm:A}]
For a lift $\hat y$ of $y$ as above with $n\ge k+1$ and generic heights, the triangulations $\lo(w)$ and $\up(w)$ are exactly
$n-k$ flips apart if and only if $\partial P$ is a stacked sphere. In that case some split sequence of the
bisection ends in $n-k$ simplices that tile $P$, and they form the stacking triangulation of $P$. Otherwise no
split sequence ending in simplices tiles $P$.
\end{theoremB}

That a $k$-polytope with $n$ vertices has a triangulation with $n-k$ simplices exactly when it is stacked is
classical \cite[§4]{BDRG04}, who credit Rothschild and Straus \cite{RothschildStraus85}. Their proof cuts
the polytope recursively along hyperplanes spanned by vertex cuts, much as the bisection does. The stacking
triangulation is unique \cite[§16.5]{LeeSantos17}. The point of Theorem~B is its first clause: a
characterization by the flip distance between the floor and the roof of the lift.

\subsection{Further results}
Section~\ref{sec:zonotopal} records the dictionary with regular fine zonotopal tilings \cite{GPW19}:
\begin{itemize}[leftmargin=2em]
\item the chambers of the height space are the regular fine zonotopal tilings;
\item the candidate splitting hyperplanes are the tiles;
\item $\lo(w)$ and $\up(w)$ are the extreme levels.
\end{itemize}

\begin{theoremC}[Theorem~\ref{thm:C}]
If $P$ is stacked and $n\ge k+2$, no simplex of its stacking triangulation is a flip of the regular fine
zonotopal tiling $\mathcal{T}_w$ of the zonotope of $\{(y_i,1)\}$ \cite[Def.~5.6]{GPW19}. In particular no such
simplex spans a facet of the chamber of $w$. For $k=3$ none is a square face of the trivalent plabic graphs
cut from $\mathcal{T}_w$ at its levels.
\end{theoremC}

The trivalent graphs matter here. Galashin, Postnikov and Williams attach square moves to bipartite plabic
graphs, whose moves are the edges of the higher secondary polytopes \cite[Thm.~2.7]{GPW19}. In that bipartite
sense the leaf caps of a stacking triangulation \emph{are} square moves, at levels $2$ and $n-2$
(Remark~\ref{rem:bipartite}).

\begin{theoremD}[Proposition~\ref{prop:D}]
If every pair of points of $y$ spans an edge of $\conv(y)$ and $n\ge k+2$, then $P$ is never stacked. In
particular, for the configurations arising from $\mathrm{Gr}_{>0}(k,n)$ with $k\ge 5$ and $n\ge k+2$ the
bisection never fills.
\end{theoremD}

For polygons, Section~\ref{sec:counting} counts ordered coprime pairs at flip distance $n-3$. Their generating
function satisfies a system derived in Ferudun's notes for OEIS A265279 \cite{Ferudun26}; we add that $n$ divides the count for $n\ge5$,
two refinements by the degree of a vertex, and that the curve of the generating function has genus $1$. The counts
satisfy a recurrence of order $4$ with coefficients of degree $6$, and no homogeneous recurrence with polynomial
coefficients of any degree that holds for all large $n$ is shorter: the four simple roots of the quartic factor of the
discriminant are branch points of the generating function, and each must be a singular point of the differential
operator of the recurrence, whose leading coefficient is a power of $t$ times a polynomial of degree at most the
order; at order $4$ the degree $6$ is
the least (Proposition~\ref{prop:rec}).

\begin{theoremE}[Theorems~\ref{thm:E} and~\ref{thm:bij}]
For $y=C(n,3)$, $n\ge 5$, the ordered pairs $(T,T')$ of the kind in Theorem~A that glue to a stacked sphere
are counted by $\binom{2m}{m}$, $m=n-4$.
\begin{itemize}[leftmargin=2em]
\item Each such pair is the boundary of $\{1,n\}*L$, oriented, where $L$ is a triangulated polygon on
  $\{2,\dots,n-1\}$ containing the path $2-3-\cdots-(n-1)$.
\item An explicit bijection with the centrally symmetric triangulations of a $(2m+2)$-gon (the vertices of the
  cyclohedron) passes through lattice bridges and a bijective form of the Chung--Feller theorem.
\item Under it, the number of tetrahedra of $T$ that avoid the vertex $n$ is the position of the diameter.
\end{itemize}
\end{theoremE}

The companion paper \cite[Theorem~B and Proposition~4.3]{LTC26} treats the fill criterion for arbitrary point
sets in general position, where convex position turns out to be necessary, with the same count of $n-k$
simplices. Its Theorem~E concerns planar sections of three-dimensional simplex fills: a separating plane cuts a
balanced colouring into a $(2n-4)$-gon. These sections differ from the horizontal sections of zonotopal tilings
considered here.

\subsection{Organization}
Section~\ref{sec:setting} fixes triangulations, flips and stacked spheres, and Section~\ref{sec:flip} contains
Theorem~A. Section~\ref{sec:lifts} introduces lifts and the clouds of positive points, Section~\ref{sec:bisection}
the bisection and its output, and Section~\ref{sec:fill} Theorem~B. Section~\ref{sec:zonotopal} contains the
zonotopal dictionary and Theorem~C, and Section~\ref{sec:neighborly} Theorem~D. Sections~\ref{sec:k3}
and~\ref{sec:counting} treat polygons: minimal flip distance, four-colourings and the count of stacked pairs.
Section~\ref{sec:k4} treats the cyclic polytope $C(n,3)$ and Theorem~E. Section~\ref{sec:computations} summarizes
the computations that support the arguments, exhaustive and sampled, including an independent exact
implementation, and the computations on opposite pairs at the diameter of the flip graph of a polygon.

\section{Setting}\label{sec:setting}

Throughout, $k\ge 3$, and $y=(y_1,\dots,y_n)$ is a configuration in $\R^{k-1}$ in \emph{convex position}
(each $y_i$ is a vertex of $Q=\conv(y)$) and \emph{general position} (no $k$ points lie on an affine
hyperplane). Indices are identified with points.

\begin{definition}[Triangulations, circuits, flips]\leavevmode
\begin{itemize}[leftmargin=2em]
\item \textbf{Triangulations.} A triangulation of a region $R\subseteq Q$ on $y$ is a set of $k$-subsets
  (\emph{cells}) whose simplices cover $R$ and meet face to face. Ridges are $(k-1)$-subsets of cells. A ridge is
  interior if it is not contained in $\partial R$. By convex position, every triangulation of $Q$ uses every
  point.
\item \textbf{Circuits.} Every $(k+1)$-subset $Z$ is a circuit. Its affine dependency is unique up to scale and
  has only nonzero coefficients, whose signs give a partition $Z=Z^+\sqcup Z^-$ with
  $\conv(Z^+)\cap\conv(Z^-)\neq\emptyset$. The two triangulations of $\conv(Z)$ are
  $T_Z^{\pm}=\{Z\setminus\{z\}:z\in Z^{\pm}\}$; we call them the two \emph{sides} of $Z$.
\item \textbf{Flips.} A flip along $Z$ replaces $T_Z^{\pm}$ by $T_Z^{\mp}$ inside a triangulation containing all
  of $T_Z^{\pm}$. The circuit spans $\R^{k-1}$, so no link condition arises. The \emph{flip distance} $d(T,T')$ is the length of a shortest
  flip path from $T$ to $T'$ in the flip graph of \emph{all} triangulations of the region on $y$, not only the regular
  ones, and $d(T,T')=+\infty$ if there is no such path. The flip graph of the triangulations of a cyclic polytope is
  connected \cite{Rambau97}; for $k\le 3$ this is classical, and in general see \cite{DRS10}.
\end{itemize}
\end{definition}

\begin{definition}[Admissible pairs; stacked]
Two triangulations $T,T'$ of the same region are \emph{admissible} if they share no cell and no interior ridge.
Gluing $T$ and $T'$ along their common boundary gives a pure $(k-1)$-dimensional complex $T\cup T'$. For
$k\ge4$ it need not be a manifold: admissible pairs may share an interior face of dimension at most $k-3$.

A \emph{stacked $k$-ball} is obtained from a $k$-simplex by repeatedly gluing a new $k$-simplex along one facet,
with one new vertex each time. A \emph{stacked sphere} is the boundary of a stacked ball. A $(k-1)$-sphere is
stacked iff it can be reduced to $\partial\Delta^k$ by repeatedly removing a vertex that lies in exactly $k$
facets, replacing its star by the facet on its $k$ neighbours. We say $T\cup T'$ is stacked if it is the
boundary of a stacked $k$-ball.
\end{definition}

\section{Flip distance and stacked spheres}\label{sec:flip}

Two ingredients give Theorem~A: Lemma~\ref{lem:sides} for the converse, and the history complex of a flip
path for the lower bound and its equality case.

\begin{lemma}[Two sides of a circuit never share a triangulation]\label{lem:sides}
Let $Z$ be a circuit, $z_1\in Z^+$ and $z_2\in Z^-$. The simplices $Z\setminus\{z_1\}$ and $Z\setminus\{z_2\}$ do
not meet face to face.
\end{lemma}
\begin{proofcand}
The Radon point $p=\sum_{z\in Z^+}\lambda_z z=\sum_{z\in Z^-}\mu_z z$, with all $\lambda_z,\mu_z>0$, lies in both
simplices, since they contain $Z^-$ and $Z^+$ respectively. If they met face to face, $p$ would lie in their
common face $\conv(Z\setminus\{z_1,z_2\})$, say $p=\sum_{z\ne z_1,z_2}\gamma_z z$. Then
$\sum_{Z^+}\lambda_z z-\sum\gamma_z z=0$ is an affine dependency on $Z$. It is nonzero, since its coefficient at
$z_1$ is $\lambda_{z_1}>0$, and its coefficient at $z_2$ is $0$. The dependency of a circuit in general position is
unique up to scale and has no zero coefficient.
\end{proofcand}

\begin{definition}[History complex]
Let $T_0\to T_1\to\dots\to T_d$ be a flip path. The \emph{history complex} $H$ has one $k$-simplex for each flip,
on the vertices of its circuit. Its $(k-1)$-faces are the \emph{occurrences}: maximal time intervals during
which a cell is present.
\begin{itemize}[leftmargin=2em]
\item An occurrence is produced by a flip, or belongs to $T_0$.
\item It is consumed by a flip, or survives into $T_d$.
\item Two simplices are adjacent in $H$ when one produces an occurrence the other consumes.
\end{itemize}
Each face of a flip's simplex belongs to exactly one occurrence, and each occurrence lies in at most two
simplices. ($H$ is a $\Delta$-complex: one $k$-set can carry several occurrences. The \emph{label complex} of the
proof below forgets the time.)
\end{definition}

\begin{figure}[t]
\centering
\begin{tikzpicture}[line join=round]
\node[anchor=west, font=\small] at (-1.0,0.75) {(a)};
\fill[floorc!14] (0.5,0)--(0.25,0.5)--(-0.25,0.5)--cycle;
\fill[floorc!14] (0.5,0)--(-0.25,0.5)--(-0.5,0)--cycle;
\fill[floorc!14] (0.5,0)--(-0.5,0)--(-0.25,-0.5)--cycle;
\fill[floorc!14] (0.5,0)--(-0.25,-0.5)--(0.25,-0.5)--cycle;
\draw[ink, line width=0.6pt] (0.5,0)--(0.25,0.5)--(-0.25,0.5)--(-0.5,0)--(-0.25,-0.5)--(0.25,-0.5)--cycle;
\draw[floorc, line width=0.9pt] (0.5,0)--(-0.25,0.5);
\draw[floorc, line width=0.9pt] (0.5,0)--(-0.5,0);
\draw[floorc, line width=0.9pt] (0.5,0)--(-0.25,-0.5);
\node[font=\tiny, inner sep=0.5pt] at (0.608,0) {$1$};
\node[font=\tiny, inner sep=0.5pt] at (0.298,0.597) {$2$};
\node[font=\tiny, inner sep=0.5pt] at (-0.298,0.597) {$3$};
\node[font=\tiny, inner sep=0.5pt] at (-0.608,0) {$4$};
\node[font=\tiny, inner sep=0.5pt] at (-0.298,-0.597) {$5$};
\node[font=\tiny, inner sep=0.5pt] at (0.298,-0.597) {$6$};
\node[font=\tiny] at (0,-0.8) {$T^-$};
\draw[-latex, ink!70] (0.62,0) -- (1.03,0);
\fill[ink!14] (2.15,0)--(1.9,0.5)--(1.15,0)--cycle;
\fill[ink!14] (2.15,0)--(1.15,0)--(1.4,-0.5)--cycle;
\fill[ink!14] (2.15,0)--(1.4,-0.5)--(1.9,-0.5)--cycle;
\fill[ink!14] (1.9,0.5)--(1.4,0.5)--(1.15,0)--cycle;
\fill[cutc!45] (2.15,0)--(1.9,0.5)--(1.4,0.5)--(1.15,0)--cycle;
\draw[ink, line width=0.6pt] (2.15,0)--(1.9,0.5)--(1.4,0.5)--(1.15,0)--(1.4,-0.5)--(1.9,-0.5)--cycle;
\draw[ink, line width=0.9pt] (2.15,0)--(1.15,0);
\draw[ink, line width=0.9pt] (2.15,0)--(1.4,-0.5);
\draw[cutc!80!black, line width=1.1pt] (1.9,0.5)--(1.15,0);
\draw[ink!60, dashed, line width=0.5pt] (2.15,0)--(1.4,0.5);
\node[font=\tiny] at (1.65,-0.8) {$1234$};
\draw[-latex, ink!70] (2.27,0) -- (2.68,0);
\fill[ink!14] (3.8,0)--(3.55,0.5)--(3.05,-0.5)--cycle;
\fill[ink!14] (3.8,0)--(3.05,-0.5)--(3.55,-0.5)--cycle;
\fill[ink!14] (3.55,0.5)--(3.05,0.5)--(2.8,0)--cycle;
\fill[ink!14] (3.55,0.5)--(2.8,0)--(3.05,-0.5)--cycle;
\fill[cutc!45] (3.8,0)--(3.55,0.5)--(2.8,0)--(3.05,-0.5)--cycle;
\draw[ink, line width=0.6pt] (3.8,0)--(3.55,0.5)--(3.05,0.5)--(2.8,0)--(3.05,-0.5)--(3.55,-0.5)--cycle;
\draw[ink, line width=0.9pt] (3.8,0)--(3.05,-0.5);
\draw[ink, line width=0.9pt] (3.55,0.5)--(2.8,0);
\draw[cutc!80!black, line width=1.1pt] (3.55,0.5)--(3.05,-0.5);
\draw[ink!60, dashed, line width=0.5pt] (3.8,0)--(2.8,0);
\node[font=\tiny] at (3.3,-0.8) {$1245$};
\draw[-latex, ink!70] (3.92,0) -- (4.33,0);
\fill[roofc!14] (5.45,0)--(5.2,0.5)--(5.2,-0.5)--cycle;
\fill[roofc!14] (5.2,0.5)--(4.7,0.5)--(4.45,0)--cycle;
\fill[roofc!14] (5.2,0.5)--(4.45,0)--(4.7,-0.5)--cycle;
\fill[roofc!14] (5.2,0.5)--(4.7,-0.5)--(5.2,-0.5)--cycle;
\fill[cutc!45] (5.45,0)--(5.2,0.5)--(4.7,-0.5)--(5.2,-0.5)--cycle;
\draw[ink, line width=0.6pt] (5.45,0)--(5.2,0.5)--(4.7,0.5)--(4.45,0)--(4.7,-0.5)--(5.2,-0.5)--cycle;
\draw[roofc, line width=0.9pt] (5.2,0.5)--(4.45,0);
\draw[roofc, line width=0.9pt] (5.2,0.5)--(4.7,-0.5);
\draw[cutc!80!black, line width=1.1pt] (5.2,0.5)--(5.2,-0.5);
\draw[ink!60, dashed, line width=0.5pt] (5.45,0)--(4.7,-0.5);
\node[font=\tiny] at (4.95,-0.8) {$1256\;=T^+$};
\draw[ink, line width=0.7pt] (6.55,0.25)--(7.4,0.25);
\draw[ink, line width=0.7pt] (7.4,0.25)--(8.25,0.25);
\node[draw=ink, fill=cutc!35, rounded corners=1.5pt, font=\tiny, inner sep=1.5pt] at (6.55,0.25) {$1234$};
\node[draw=ink, fill=cutc!35, rounded corners=1.5pt, font=\tiny, inner sep=1.5pt] at (7.4,0.25) {$1245$};
\node[draw=ink, fill=cutc!35, rounded corners=1.5pt, font=\tiny, inner sep=1.5pt] at (8.25,0.25) {$1256$};
\node[anchor=west, font=\small] at (-1.0,-2.25) {(b)};
\fill[floorc!14] (0.5,-3)--(0.25,-2.5)--(-0.25,-2.5)--cycle;
\fill[floorc!14] (0.5,-3)--(-0.25,-2.5)--(-0.25,-3.5)--cycle;
\fill[floorc!14] (0.5,-3)--(-0.25,-3.5)--(0.25,-3.5)--cycle;
\fill[floorc!14] (-0.25,-2.5)--(-0.5,-3)--(-0.25,-3.5)--cycle;
\draw[ink, line width=0.6pt] (0.5,-3)--(0.25,-2.5)--(-0.25,-2.5)--(-0.5,-3)--(-0.25,-3.5)--(0.25,-3.5)--cycle;
\draw[floorc, line width=0.9pt] (0.5,-3)--(-0.25,-2.5);
\draw[floorc, line width=0.9pt] (0.5,-3)--(-0.25,-3.5);
\draw[floorc, line width=0.9pt] (-0.25,-2.5)--(-0.25,-3.5);
\node[font=\tiny, inner sep=0.5pt] at (0.608,-3) {$1$};
\node[font=\tiny, inner sep=0.5pt] at (0.298,-2.403) {$2$};
\node[font=\tiny, inner sep=0.5pt] at (-0.298,-2.403) {$3$};
\node[font=\tiny, inner sep=0.5pt] at (-0.608,-3) {$4$};
\node[font=\tiny, inner sep=0.5pt] at (-0.298,-3.597) {$5$};
\node[font=\tiny, inner sep=0.5pt] at (0.298,-3.597) {$6$};
\node[font=\tiny] at (0,-3.8) {$T^-$};
\draw[-latex, ink!70] (0.62,-3) -- (1.03,-3);
\fill[ink!14] (2.15,-3)--(1.9,-2.5)--(1.4,-3.5)--cycle;
\fill[ink!14] (2.15,-3)--(1.4,-3.5)--(1.9,-3.5)--cycle;
\fill[ink!14] (1.9,-2.5)--(1.4,-2.5)--(1.4,-3.5)--cycle;
\fill[ink!14] (1.4,-2.5)--(1.15,-3)--(1.4,-3.5)--cycle;
\fill[cutc!45] (2.15,-3)--(1.9,-2.5)--(1.4,-2.5)--(1.4,-3.5)--cycle;
\draw[ink, line width=0.6pt] (2.15,-3)--(1.9,-2.5)--(1.4,-2.5)--(1.15,-3)--(1.4,-3.5)--(1.9,-3.5)--cycle;
\draw[ink, line width=0.9pt] (2.15,-3)--(1.4,-3.5);
\draw[cutc!80!black, line width=1.1pt] (1.9,-2.5)--(1.4,-3.5);
\draw[ink, line width=0.9pt] (1.4,-2.5)--(1.4,-3.5);
\draw[ink!60, dashed, line width=0.5pt] (2.15,-3)--(1.4,-2.5);
\node[font=\tiny] at (1.65,-3.8) {$1235$};
\draw[-latex, ink!70] (2.27,-3) -- (2.68,-3);
\fill[ink!14] (3.8,-3)--(3.55,-2.5)--(3.55,-3.5)--cycle;
\fill[ink!14] (3.55,-2.5)--(3.05,-2.5)--(3.05,-3.5)--cycle;
\fill[ink!14] (3.55,-2.5)--(3.05,-3.5)--(3.55,-3.5)--cycle;
\fill[ink!14] (3.05,-2.5)--(2.8,-3)--(3.05,-3.5)--cycle;
\fill[cutc!45] (3.8,-3)--(3.55,-2.5)--(3.05,-3.5)--(3.55,-3.5)--cycle;
\draw[ink, line width=0.6pt] (3.8,-3)--(3.55,-2.5)--(3.05,-2.5)--(2.8,-3)--(3.05,-3.5)--(3.55,-3.5)--cycle;
\draw[ink, line width=0.9pt] (3.55,-2.5)--(3.05,-3.5);
\draw[cutc!80!black, line width=1.1pt] (3.55,-2.5)--(3.55,-3.5);
\draw[ink, line width=0.9pt] (3.05,-2.5)--(3.05,-3.5);
\draw[ink!60, dashed, line width=0.5pt] (3.8,-3)--(3.05,-3.5);
\node[font=\tiny] at (3.3,-3.8) {$1256$};
\draw[-latex, ink!70] (3.92,-3) -- (4.33,-3);
\fill[ink!14] (5.45,-3)--(5.2,-2.5)--(5.2,-3.5)--cycle;
\fill[ink!14] (5.2,-2.5)--(4.7,-2.5)--(4.45,-3)--cycle;
\fill[ink!14] (5.2,-2.5)--(4.45,-3)--(4.7,-3.5)--cycle;
\fill[ink!14] (5.2,-2.5)--(4.7,-3.5)--(5.2,-3.5)--cycle;
\fill[cutc!45] (5.2,-2.5)--(4.7,-2.5)--(4.45,-3)--(4.7,-3.5)--cycle;
\draw[ink, line width=0.6pt] (5.45,-3)--(5.2,-2.5)--(4.7,-2.5)--(4.45,-3)--(4.7,-3.5)--(5.2,-3.5)--cycle;
\draw[cutc!80!black, line width=1.1pt] (5.2,-2.5)--(4.45,-3);
\draw[ink, line width=0.9pt] (5.2,-2.5)--(4.7,-3.5);
\draw[ink, line width=0.9pt] (5.2,-2.5)--(5.2,-3.5);
\draw[ink!60, dashed, line width=0.5pt] (4.7,-2.5)--(4.7,-3.5);
\node[font=\tiny] at (4.95,-3.8) {$2345$};
\draw[-latex, ink!70] (5.57,-3) -- (5.98,-3);
\fill[roofc!14] (7.1,-3)--(6.85,-2.5)--(6.85,-3.5)--cycle;
\fill[roofc!14] (6.85,-2.5)--(6.35,-2.5)--(6.1,-3)--cycle;
\fill[roofc!14] (6.85,-2.5)--(6.1,-3)--(6.85,-3.5)--cycle;
\fill[roofc!14] (6.1,-3)--(6.35,-3.5)--(6.85,-3.5)--cycle;
\fill[cutc!45] (6.85,-2.5)--(6.1,-3)--(6.35,-3.5)--(6.85,-3.5)--cycle;
\draw[ink, line width=0.6pt] (7.1,-3)--(6.85,-2.5)--(6.35,-2.5)--(6.1,-3)--(6.35,-3.5)--(6.85,-3.5)--cycle;
\draw[roofc, line width=0.9pt] (6.85,-2.5)--(6.1,-3);
\draw[roofc, line width=0.9pt] (6.85,-2.5)--(6.85,-3.5);
\draw[cutc!80!black, line width=1.1pt] (6.1,-3)--(6.85,-3.5);
\draw[ink!60, dashed, line width=0.5pt] (6.85,-2.5)--(6.35,-3.5);
\node[font=\tiny] at (6.6,-3.8) {$2456\;=T^+$};
\draw[ink, line width=0.7pt] (8.75,-2.35)--(9.35,-2.95);
\draw[ink, line width=0.7pt] (8.75,-2.35)--(8.15,-2.95);
\draw[ink, line width=0.7pt] (9.35,-2.95)--(8.75,-3.55);
\draw[ink, line width=0.7pt] (8.15,-2.95)--(8.75,-3.55);
\node[draw=ink, fill=cutc!35, rounded corners=1.5pt, font=\tiny, inner sep=1.5pt] at (8.75,-2.35) {$1235$};
\node[draw=ink, fill=cutc!35, rounded corners=1.5pt, font=\tiny, inner sep=1.5pt] at (9.35,-2.95) {$1256$};
\node[draw=ink, fill=cutc!35, rounded corners=1.5pt, font=\tiny, inner sep=1.5pt] at (8.15,-2.95) {$2345$};
\node[draw=ink, fill=cutc!35, rounded corners=1.5pt, font=\tiny, inner sep=1.5pt] at (8.75,-3.55) {$2456$};
\end{tikzpicture}
\caption{Shortest flip paths from $\lo(w)$ to $\up(w)$ for the two lifts of Figure~\ref{fig:lifts}, found by
breadth-first search over the $14$ triangulations of the hexagon. Each flip is labelled by its circuit, which is
shaded; the diagonal it removes is dashed. Right: the history complex, with one node per flip and an edge when one
flip produces a triangle that the other consumes. (a)~$d(\lo,\up)=3=n-k$. The history complex is a path, and its
simplices $1234$, $1245$, $1256$ form the stacking triangulation of $P$. (b)~$d(\lo,\up)=4$, and the history
complex is a $4$-cycle.}
\label{fig:flips}
\end{figure}

\begin{lemma}[Connectivity]\label{lem:connected}
If $(T_0,T_d)$ is an admissible pair of triangulations of $Q$, the history complex of any flip path between them
is connected, and its simplices cover all $n$ points.
\end{lemma}
\begin{proofcand}
\emph{Covering.} Every cell of $T_0$ must be consumed, because $T_0$ and $T_d$ share no cell, and a flip consumes
only cells contained in its circuit.

\emph{Connectivity.} Split the flips into components of the adjacency relation. A component consumes only
occurrences it produced itself, or cells of $T_0$. Let $R_C$ be the union of the cells of $T_0$ first consumed by
the component $C$. Call a cell \emph{owned} by $C$ if it is one of these cells of $T_0$, or an occurrence produced
by a flip of $C$.
\begin{itemize}[leftmargin=2em]
\item \emph{The union of the owned present cells is invariant.} At time $0$ the owned present cells are the cells of
  $T_0$ first consumed by $C$, and their union is $R_C$. A flip of another component consumes and produces only cells
  owned by that component, so it does not change the cells owned by $C$. A flip of $C$ along a circuit $Z$ consumes
  the cells of one side of $Z$. Each of them is a cell of $T_0$ first consumed by this flip, or an occurrence produced
  by an adjacent flip, so it is owned by $C$ and, by induction along the flips of $C$, lies in $R_C$. The cells
  consumed and the cells produced are the two triangulations of the one polytope $\conv(Z)$. So the flip replaces owned
  cells by owned cells with the same union. Hence $\conv(Z)\subseteq R_C$ for every flip of $C$, and the owned
  present cells always cover $R_C$.
\item \emph{The boundary triangulation is invariant.} A flip changes only the ridges that lie in the interior of
  $\conv(Z)\subseteq R_C$, and these do not lie in $\partial R_C$. So the triangulation induced on $\partial R_C$ never
  changes.
\end{itemize}
Suppose there were two components. The cells of $T_0$ are connected through interior ridges, so some interior
ridge of $T_0$ lies on $\partial R_C\cap\partial R_{C'}$. It persists into $T_d$, contradicting admissibility.
\end{proofcand}

\begin{theorem}\label{thm:B}
Let $(T,T')$ be admissible triangulations of $Q$. Then $d(T,T')\ge n-k$, with equality iff $T\cup T'$ is
stacked.
\end{theorem}
\begin{proofcand}
\emph{Lower bound.} Order the simplices of the history complex of a flip path by breadth-first search. Each new
simplex shares an occurrence, hence $k$ labels, with an earlier one, so it adds at most one label. All $n$
labels occur (Lemma~\ref{lem:connected}). Hence $n\le(k+1)+(d-1)$.

\emph{Equality implies stacked.} Suppose $d=n-k$.
\begin{itemize}[leftmargin=2em]
\item Every simplex after the first adds exactly one label $v$. Its other faces contain $v$, so they share no
  occurrence with an earlier simplex.
\item Its old face shares its single occurrence with its breadth-first parent, and an occurrence has only two
  ends. So the adjacency graph is a tree, and the label complex $B$ is a stacked ball.
\item A $k$-set $F$ lying in two or more simplices is the old face of each later one. The second must share the
  first one's $F$-occurrence, and a third would need that occurrence to have three ends. So $F$ lies in at most
  two simplices and has exactly one occurrence.
\item Hence the $k$-sets in exactly one simplex are exactly the cells of $T\sqcup T'$: every cell of $T$ is
  consumed and every cell of $T'$ is produced, by admissibility.
\end{itemize}
So $T\cup T'=\partial B$ is stacked.

\emph{Stacked implies equality.} Here only an upper bound is needed. We show, by induction on $n$: if $T,T'$ are
admissible triangulations of a region $R$, both using every point of $y$, and $T\cup T'=\partial B$ for a stacked
ball $B$, then there is a flip path from $T$ to $T'$ of length $n-k$.
\begin{itemize}[leftmargin=2em]
\item \emph{Base.} If $n=k+1$, then $T\cup T'=\partial\Delta^k$ has $k+1$ facets, all of the form $Z\setminus z$.
  By Lemma~\ref{lem:sides}, $T$ lies in one side of $Z$ and $T'$ in one side. They are not in the same side,
  since a side has at most $k$ cells. So $T$ and $T'$ are the two sides: one flip.
\item \emph{A leaf.} Otherwise let $\sigma=v\cup N$ be a leaf of $B$, glued to the rest of $B$ along $N$, and let
  $Z=\sigma$. Then $v$ lies in exactly the $k$ facets $Z\setminus\{u\}$, $u\in N$, of $\partial B$, and $N$ is an
  interior face of $B$, so $N\notin T\cup T'$.
\item \emph{Opposite sides.} By Lemma~\ref{lem:sides}, the cells of $T$ at $v$ lie in one side of $Z$, and so do
  those of $T'$. They lie in different sides: a cell of $T$ and a cell of $T'$ in one side of $Z$ are two cells of
  one triangulation of $\conv(Z)$, so they share a ridge lying in the interior of their union, which is contained
  in $R$; it would be a common interior ridge. Both sets are nonempty, since both triangulations use $v$.
\item \emph{The flip.} Let $\varepsilon$ be the side containing the cell $N=Z\setminus v$. Every cell of the other
  side $-\varepsilon$ contains $v$. If the cells of $T'$ at $v$ lie in side $\varepsilon$, then all cells of side
  $-\varepsilon$, being facets of $\partial B$ at $v$, belong to $T$. One flip turns $T$ into $T_1$, whose cells at
  $v$ are those of $T'$, together with $N$. Otherwise exchange the roles of $T$ and $T'$ and reverse the path.
\item \emph{The reduction.} Remove the common cells at $v$. The remainders $\tilde T=T_1\setminus\{\text{cells at
  }v\}\ni N$ and $\tilde T'$ triangulate the same region $\tilde R=\overline{R\setminus|{\rm star}(v)|}$, the
  closure of the complement in $R$ of the closed star of $v$, that is, of the union of the cells at $v$, which
  $T_1$ and $T'$ share.
  \begin{itemize}[leftmargin=1.5em]
  \item They use every point of $y\setminus v$. Let $u\ne v$. The cells of $T_1$ and of $T'$ at $v$ coincide, and
    they lie in $Z$. If $u\notin Z$, every cell of $T_1$ and of $T'$ at $u$ avoids $v$, so it belongs to $\tilde T$,
    respectively $\tilde T'$; and $T_1$ and $T'$ use $u$. If $u\in N=Z\setminus v$, then $u$ is a point of the cell
    $N\in\tilde T$, hence of $\tilde R$, and $\tilde T'$ covers $\tilde R$, so $u$ lies in some cell of $\tilde T'$.
    Since $u$ is an extreme point of $Q\supseteq\tilde R$, it is then a vertex of that cell. (And $\tilde T$ uses $u$
    through its cell $N$.)
  \item They share no cell: $N\notin T'$, and the rest of $\tilde T$ lies in $T$.
  \item They share no interior ridge, since $\tilde T\cup\tilde T'=\partial(B\setminus\sigma)$ is a sphere, so a
    ridge lies in exactly two of its facets.
  \end{itemize}
\item \emph{Induction.} Induction gives $n-1-k$ further flips, which stay inside $\tilde R$. In total
  $1+(n-1-k)=n-k$.
\end{itemize}
\end{proofcand}

\begin{remark}[The hypothesis is needed]\label{rem:hypothesis}
Without the absence of a common interior ridge the bound $d\ge n-k$ fails already for $k=3$. Take the convex hexagon
with vertices $1,\dots,6$ in order and the triangulations given by their diagonals,
$T=\{13,14,15\}$ and $T'=\{24,14,46\}$. Their triangles are $123,134,145,156$ and $124,234,146,456$, so they share
no cell. They share the diagonal $14$, an interior ridge. Flipping $13$ to $24$ in the quadrilateral $1234$ and
$15$ to $46$ in the quadrilateral $1456$, which are independent, turns $T$ into $T'$, and one flip cannot, since $T$ and $T'$
differ in two diagonals. So $d(T,T')=2<3=n-3$ (an exact breadth-first search over the $14$ triangulations
confirms this). The history complex of this path has two components, one in each quadrilateral. Lemma~\ref{lem:connected} uses the absence of a common interior ridge, and here it fails. In the same hexagon
every pair of triangulations with no common cell and no common interior ridge, that is no common diagonal, is
at distance $3$ or more.
\end{remark}

\section{Lifts}\label{sec:lifts}

Lifting the points by one more coordinate produces the pairs of triangulations to which Section~\ref{sec:fill}
applies Theorem~\ref{thm:B}, and it connects them with the clouds of positive points of the introduction.

\begin{definition}[Lifts]
For heights $w\in\R^n$, let $\hat y_i=(y_i,w_i)\in\R^k$ and $P=\conv(\hat y)$. For generic $w$, no $k+1$ lifted
points lie on a hyperplane. The lower facets of $P$ project to a triangulation $\lo(w)$ of $Q$ and the upper
facets to $\up(w)$, so $\up(w)=\lo(-w)$. We write
\[
A_I(w)=\det\begin{bmatrix}1&\cdots&1\\ y_{i_0}&\cdots&y_{i_k}\\ w_{i_0}&\cdots&w_{i_k}\end{bmatrix},
\qquad I=\{i_0<\dots<i_k\}.
\]
This is linear in $w$, and the \emph{walls} $\{A_I=0\}$ cut the height space into chambers.
\end{definition}

\begin{lemma}\label{lem:lift-admissible}
For generic $w$, $(\lo(w),\up(w))$ is admissible, and $\partial P$ is the glued sphere $\lo(w)\cup\up(w)$.
\end{lemma}
\begin{proofcand}
No facet of $P$ is vertical: a vertical facet would put $k$ lifted points over an affine hyperplane of
$\R^{k-1}$, contrary to general position. So every facet is lower or upper, not both, and no cell is shared. A
ridge of $P$ lies in exactly two facets, so an interior ridge of both $\lo(w)$ and $\up(w)$, which would lie in
two lower and two upper facets, is impossible. The faces of $P$ over $\partial Q$ are the lifts of the faces of
$Q$, cut out by vertical supporting hyperplanes. So $\partial P$ is the union of the lower and upper facets,
glued along the lift of $\partial Q$.
\end{proofcand}

We call $\lo(w)$ the \emph{floor} and $\up(w)$ the \emph{roof}. By Lemma~\ref{lem:lift-admissible},
Theorem~\ref{thm:B} applies to them (Theorem~\ref{thm:A}(i)).

\begin{remark}[The secondary polytope]\label{rem:secondary}
The flip graph restricted to regular triangulations is the edge graph of the secondary polytope $\Sigma(y)$, of
dimension $n-k$ \cite{GKZ94,BilleraSturmfels92}. For a lift, $\lo(w)$ and $\up(w)$ are the vertices of
$\Sigma(y)$ at which the linear functionals given by $w$ and $-w$ are extremal \cite{GKZ94,DRS10}. For $k=3$,
where $\Sigma(y)$ is the associahedron, a simple polytope, and admissible means sharing no diagonal, Theorem~A's
bound is the classical bound for vertices sharing no facet, and it is attained exactly by stacked pairs. For
$k\ge4$, admissibility is not the same as sharing no facet of $\Sigma(y)$, and Theorem~A is not a statement about
the polytope alone.

\emph{Opposite pairs.} Call $(T,T')$ \emph{opposite} if $T=\lo(w)$ and $T'=\up(w)$ for one lift $w$. This is
stronger than being admissible, and it depends on the coordinates of $y$, not only on the two triangulations. Take
$k=3$ and the hexagon $y_i=(t_i,t_i^2)$, $i=0,\dots,5$, and the stacked admissible pair $T=\{015,124,145,234\}$,
$T'=\{012,025,235,345\}$ (triangles by their indices). For $t=(0,1,2,3,4,5)$ it is not opposite: with
$w_0=w_1=w_2=0$, three of the strict local convexity conditions read $5w_4-3w_5>0$, $3w_3-w_4>0$ and
$w_5-5w_3>0$, and the first plus five times the second plus three times the third vanishes identically. For
$t=(0,1,2,3,4,6)$ the heights $w=(0,0,0,-8,-25,-63)$ realize it. Theorem~A concerns all admissible pairs.

\emph{Higher associahedra.} For the higher associahedra of \cite{GPW19}, whose edges are square moves of plabic
graphs, the distance question is open \cite[Conjecture~2.10]{GPW19}. The analogue of the bound of Theorem~A, that
two plabic graphs with no common mutable face label are at least the number of mutable labels apart, is immediate;
when it is attained is not addressed here.
\end{remark}

\emph{Clouds of positive points.} The point clouds of the introduction come from the totally positive
Grassmannian, and their order type is that of a lift.

\begin{lemma}[The cloud of a positive point]\label{lem:native}
Let $M$ be a $k\times n$ matrix with all maximal minors positive whose columns lie in the half-space
$\{x_k>0\}$. Write $x_i=\lambda_i(y_i,1)$ with $\lambda_i>0$ and $w_i=1/\lambda_i$. For $g\in GL_k$ and any
$(k+1)$-subset $I$,
\[
\det\begin{bmatrix}1\\ gM\end{bmatrix}_I=-\det(g)\Bigl(\prod_{i\in I}\lambda_i\Bigr)A_I(w).
\]
The configuration $y$ has all $k$-point orientations of one sign (the alternating oriented matroid), so it is in
convex and general position.
\end{lemma}
\begin{proofcand}
$\left[\begin{smallmatrix}1\\ gM\end{smallmatrix}\right]
=\operatorname{diag}(1,g)\left[\begin{smallmatrix}1\\ M\end{smallmatrix}\right]$. Column $i$ of
$\left[\begin{smallmatrix}1\\ M\end{smallmatrix}\right]$ is $\lambda_i(w_i,y_i,1)$. Swapping the first and last
rows is one transposition, which gives the sign. The minors of $M$ are $\prod\lambda\cdot\det[y;1]_J$.
\end{proofcand}

\section{The bisection and its output}\label{sec:bisection}

This section defines the bisection of the introduction for an arbitrary point set and describes its output. Let $X$ be a set of $n\ge k+1$ points in $\R^k$ in general position.

\begin{definition}[Bisection]
A \emph{cell} is a subset $C\subseteq X$ together with a list of \emph{inherited facets}, $k$-subsets of $C$.
A $k$-subset $F\subseteq C$ is an \emph{admissible split} of $C$ if:
\begin{itemize}[leftmargin=2em]
\item the affine hyperplane $H_F$ it spans leaves points of $C\setminus F$ strictly on both sides; and
\item $H_F$ does not meet the relative interior of $\conv(G)$ for any inherited facet $G$.
\end{itemize}
Splitting $C$ along $F$ produces the cells $C^{\pm}\cup F$, where $C^{\pm}$ are the two sides. Each child
inherits $F$ and those inherited facets of $C$ that it contains. A \emph{split sequence} splits cells until no
cell has an admissible split. The terminal cells are the \emph{tiles}.
\end{definition}

By induction, every inherited facet of a cell is a facet of the cell's convex hull: a face of the parent's hull
contained in a child stays a face of the child's hull.

\begin{proposition}\label{prop:output}
Suppose every terminal cell has $k+1$ points. (The lexicographic rule always ends so, by Proposition~\ref{prop:lexend};
arbitrary admissible choices need not \cite[Proposition~4.9]{LTC26}.) Then:
\begin{enumerate}[label=(\alph*)]
\item there are exactly $n-k$ tiles, and every point of $X$ is a vertex of one;
\item every $k$-subset lies in at most two tiles, and two tiles share a $k$-subset exactly when it is a split
  facet; this adjacency is a tree;
\item the tiles meet face to face.
\end{enumerate}
In particular the tiles form a stacked $k$-ball on $X$ (Lemma~\ref{lem:A}). They cover $\conv(X)$ iff their
volumes add up to $\mathrm{vol}\,\conv(X)$.
\end{proposition}
\begin{proofcand}
\begin{enumerate}[label=(\alph*)]
\item A split of a cell with $c$ points gives cells with $a+k$ and $b+k$ points, $a+b=c-k$. So the number of
  tiles $t(c)$ satisfies $t(c)=t(a+k)+t(b+k)$ and $t(k+1)=1$, hence $t(c)=c-k$.
\item Two tiles lie in the two subtrees below their lowest common split $F$, so they lie in $C^+\cup F$ and
  $C^-\cup F$ and share only points of $F$. A $k$-subset common to two tiles is therefore a split facet. Each
  split facet is inherited by both children and never cut, so it is a facet of exactly one tile on each side.
  This gives $n-k-1$ adjacencies with no cycle, since each split disconnects.
\item Each tile $\tau$ below the split $F$ lies on one side of $H_F$, so $\conv(\tau)\cap H_F=\conv(\tau\cap F)$, a
  face of $\conv(\tau)$. For two tiles on opposite sides of their lowest common split $F$, the intersection is
  $\conv(\tau\cap F)\cap\conv(\tau'\cap F)=\conv(\tau\cap\tau'\cap F)$, since $F$ is affinely independent. This is a
  face of both.
\end{enumerate}
The volume statement holds because the tiles have disjoint interiors.
\end{proofcand}

The \emph{lexicographic rule} fixes a total order of $X$ and splits every cell along its least admissible split, the
$k$-subsets being compared lexicographically in that order.

\begin{proposition}[the lexicographic rule ends in simplices]\label{prop:lexend}
Under the lexicographic rule every split contains the first $k-1$ points of the order, and every tile has $k+1$
points.
\end{proposition}
\begin{proofcand}
Let $B$ be the first $k-1$ points. Every cell contains $B$, and every inherited facet is $B$ with one more point: this
holds at the root and is kept by a split along a $k$-subset containing $B$. Let a cell have at least $k+2$ points.
Project along $\aff B$ onto a plane, sending $B$ to the origin; by general position the other points go to nonzero,
pairwise non-parallel vectors, at least three of them. Of any three such vectors, the line of one separates the other
two, so some $B\cup\{x\}$ has points of the cell strictly on both sides of its hyperplane. That hyperplane contains
$k-1$ vertices of every inherited facet, so it meets the relative interior of none, and the split is admissible. The
$k$-subsets containing $B$ come first in the lexicographic order, so the least admissible split contains $B$. Cells get
smaller, so the rule ends, and only at cells of $k+1$ points.
\end{proofcand}

For arbitrary admissible choices the conclusion fails: ten points in convex position in $\R^3$ can leave a frozen
octahedron, the smallest example \cite[Proposition~4.9]{LTC26}.

The bisection of $\mathrm{Gr}_{>0}(k,n)$ clouds is the case where $X$ is the column cloud of
Lemma~\ref{lem:native}. By that lemma its split structure is that of the lift. Different rules for choosing the
split give different tilings. The question addressed here is which configurations admit a tiling that fills.

\begin{lemma}[Counting]\label{lem:A}
Let $K$ be a pure $k$-dimensional complex on $n$ vertices in which every $(k-1)$-face lies in at most two facets
and the facet graph is connected. Then $K$ has at least $n-k$ facets. Equality holds iff the facet graph is a
tree and $K$ is a stacked $k$-ball.
\end{lemma}
\begin{proofcand}
This is standard (compare \cite[§4]{BDRG04}). Order the facets by breadth-first search in the facet graph. Each
new facet shares a $(k-1)$-face with an earlier one, so it adds at most one vertex, and $n\le (k+1)+(f-1)$.

Now suppose equality holds. Then every facet after the first adds exactly one new vertex $v$, and its other $k$
vertices form the face shared with its parent. Its remaining faces contain $v$, so they meet no earlier facet.
A later facet cannot share the parent face either, since that face already lies in two facets. So each facet has
exactly one earlier neighbour: the facet graph is a tree, and $K$ is built by the stacking operation.
\end{proofcand}

\section{When the bisection fills}\label{sec:fill}

Theorem~B combines Theorem~A, applied to the floor and the roof, with the output of the bisection.

\begin{lemma}[Caps]\label{lem:cap}
Let $P$ be a simplicial $k$-polytope with more than $k+1$ vertices, and let $v$ be a vertex lying in exactly $k$ facets. Then $v$ has exactly $k$
neighbours $N$, and $\aff(N)$ strictly separates $v$ from all vertices outside $\{v\}\cup N$. Moreover
$P=\conv(V\setminus v)\cup\conv(v\cup N)$, with $\conv(N)$ a facet of $\conv(V\setminus v)$. Hence a stacked $P$
has a geometric stacking triangulation with $n-k$ simplices.
\end{lemma}
\begin{proofcand}
The $k$ facets at $v$ are $v\cup(N\setminus u)$, $u\in N$, so $P$ lies in the cone $v+\operatorname{cone}(N-v)$. A
vertex $u=v+\sum a_j(n_j-v)$ with $\sum a_j\le1$ would lie in $\conv(v\cup N)$, so it would not be a vertex. Induct
on the number of vertices.
\end{proofcand}

\begin{theorem}\label{thm:A}
Let $X=\hat y$ be a generic lift, $n\ge k+1$. Then:
\begin{enumerate}[label=(\roman*)]
\item $d(\lo(w),\up(w))=n-k$ if and only if $\partial P$ is a stacked sphere;
\item if $\partial P$ is stacked, the split sequence that follows the stacking reduction ends in the $n-k$ simplices
  of the stacking triangulation of $P$, which tile $P$;
\item if some split sequence ends in simplices that tile $P$, then $\partial P$ is stacked, and the tiling is the
  stacking triangulation.
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[line join=round]
\fill[floorc!22, opacity=0.45] (1.094,0.3)--(-1.094,0.493)--(-0.191,1.082)--cycle;
\fill[floorc!22, opacity=0.45] (1.094,0.3)--(-0.191,1.082)--(0.902,1.646)--cycle;
\fill[floorc!22, opacity=0.45] (1.094,0.3)--(-0.902,0.204)--(-1.094,0.493)--cycle;
\fill[floorc!22, opacity=0.45] (1.094,0.3)--(0.191,0.24)--(-0.902,0.204)--cycle;
\fill[roofc!28, opacity=0.6] (0.902,1.646)--(-0.191,1.082)--(-1.094,0.493)--cycle;
\fill[roofc!28, opacity=0.6] (0.902,1.646)--(-1.094,0.493)--(-0.902,0.204)--cycle;
\fill[roofc!28, opacity=0.6] (1.094,0.3)--(0.902,1.646)--(0.191,0.24)--cycle;
\fill[roofc!28, opacity=0.6] (0.902,1.646)--(-0.902,0.204)--(0.191,0.24)--cycle;
\draw[floorc!70, dashed, line width=0.5pt] (1.094,0.3)--(-0.191,1.082);
\draw[floorc!70, dashed, line width=0.5pt] (1.094,0.3)--(-1.094,0.493);
\draw[floorc!70, dashed, line width=0.5pt] (1.094,0.3)--(-0.902,0.204);
\draw[ink, line width=0.7pt] (1.094,0.3)--(0.902,1.646);
\draw[ink, line width=0.7pt] (0.902,1.646)--(-0.191,1.082);
\draw[ink, line width=0.7pt] (1.094,0.3)--(0.191,0.24);
\draw[roofc, line width=0.7pt] (0.902,1.646)--(0.191,0.24);
\draw[ink, line width=0.7pt] (-0.191,1.082)--(-1.094,0.493);
\draw[ink, line width=0.7pt] (-1.094,0.493)--(-0.902,0.204);
\draw[ink, line width=0.7pt] (-0.902,0.204)--(0.191,0.24);
\draw[roofc, line width=0.7pt] (0.902,1.646)--(-1.094,0.493);
\draw[roofc, line width=0.7pt] (0.902,1.646)--(-0.902,0.204);
\fill[ink] (1.094,0.3) circle (0.9pt);
\node[font=\scriptsize, inner sep=1pt] at (1.319,0.253) {$1$};
\fill[ink] (0.902,1.646) circle (0.9pt);
\node[font=\scriptsize, inner sep=1pt] at (1.095,1.772) {$2$};
\fill[ink] (-0.191,1.082) circle (0.9pt);
\node[font=\scriptsize, inner sep=1pt] at (-0.244,1.305) {$3$};
\fill[ink] (-1.094,0.493) circle (0.9pt);
\node[font=\scriptsize, inner sep=1pt] at (-1.319,0.54) {$4$};
\fill[ink] (-0.902,0.204) circle (0.9pt);
\node[font=\scriptsize, inner sep=1pt] at (-1.095,0.078) {$5$};
\fill[ink] (0.191,0.24) circle (0.9pt);
\node[font=\scriptsize, inner sep=1pt] at (0.244,0.016) {$6$};
\fill[cutc, opacity=0.45] (1.094,0.3)--(0.902,1.646)--(-1.094,0.493)--cycle;
\draw[cutc!70!black, line width=0.6pt] (1.094,0.3)--(0.902,1.646)--(-1.094,0.493)--cycle;
\fill[cutc, opacity=0.45] (1.094,0.3)--(0.902,1.646)--(-0.902,0.204)--cycle;
\draw[cutc!70!black, line width=0.6pt] (1.094,0.3)--(0.902,1.646)--(-0.902,0.204)--cycle;
\node[font=\scriptsize] (r) at (4.7,0.9) {$123456$};
\node[font=\scriptsize] (b) at (3.9,0.0) {$12345$};
\node[font=\scriptsize, draw=ink, rounded corners=1pt, inner sep=1.5pt] (s) at (5.5,0.0) {$1256$};
\node[font=\scriptsize, draw=ink, rounded corners=1pt, inner sep=1.5pt] (l) at (3.2,-0.9) {$1245$};
\node[font=\scriptsize, draw=ink, rounded corners=1pt, inner sep=1.5pt] (m) at (4.6,-0.9) {$1234$};
\draw[ink] (r)--(b) (r)--(s) (b)--(l) (b)--(m);
\node[font=\tiny, fill=cutc!45, inner sep=1pt] at (4.7,0.45) {$H_{125}$};
\node[font=\tiny, fill=cutc!45, inner sep=1pt] at (3.9,-0.45) {$H_{124}$};
\end{tikzpicture}
\caption{The split sequence that fills the lift of Figure~\ref{fig:lifts}(a). Left: $P$ with the separating
triangles $124$ and $125$ shaded; their edges are edges of $P$, and neither is a facet. Right: the splits, along
$H_{125}$ and then $H_{124}$, and the three tiles, which form the stacking triangulation. For the lift of
Figure~\ref{fig:lifts}(b) no split sequence fills $P$: computed over all split sequences, the largest total
volume of the tiles is $\frac56\,\mathrm{vol}\,P$.}
\label{fig:splits}
\end{figure}

\begin{proofcand}
\begin{itemize}[leftmargin=2em]
\item (i). By Lemma~\ref{lem:lift-admissible}, $(\lo(w),\up(w))$ is admissible with $\lo(w)\cup\up(w)=\partial P$;
  apply Theorem~\ref{thm:B}.
\item (ii). Let $v_1,v_2,\dots$ be the order in which the stacking reduction removes vertices, with bases
  $N_1,N_2,\dots$, and let $P_j=\conv(V\setminus\{v_1,\dots,v_j\})$, which is stacked. Split along $N_1,N_2,\dots$ in
  turn, always in the cell with point set $V\setminus\{v_1,\dots,v_{j-1}\}$.
  \begin{itemize}[leftmargin=1.5em]
  \item By Lemma~\ref{lem:cap} applied to $P_{j-1}$, $\aff(N_j)$ strictly separates $v_j$ from the other points of the
    cell. So the split leaves points on both sides (when at least $k+2$ points remain), and its children are the
    simplex $v_j\cup N_j$ and the cell of $P_j$.
  \item It cuts no inherited facet. Every inherited facet $N_i$, $i<j$, of the cell is a facet of $P_{j-1}$. If
    $v_j\notin N_i$, then $N_i$ lies on one side of $\aff(N_j)$. If $v_j\in N_i$, then $N_i$ is one of the $k$
    facets of $P_{j-1}$ at $v_j$, so $N_i\setminus v_j\subseteq N_j$ and $\aff(N_j)$ meets $\conv(N_i)$ only in a face.
  \end{itemize}
  The simplices produced are those of the stacking triangulation, which tiles $P$ by Lemma~\ref{lem:cap}.
\item (iii). By Proposition~\ref{prop:output}, the tiling is a face-to-face triangulation of $P$ with $n-k$
  simplices, every ridge in at most two simplices, and a connected dual graph. By Lemma~\ref{lem:A} it is a
  stacked ball, with boundary $\partial P$. The stacking triangulation of a stacked polytope is unique
  \cite[§16.5]{LeeSantos17}.
\end{itemize}
\end{proofcand}

\begin{remark}\label{rem:classical}
Without the bisection, (ii) and (iii) say: $P$ has a triangulation with $n-k$ simplices iff it is stacked. This
is \cite[§4]{BDRG04}, citing \cite{RothschildStraus85}. Their proof of \cite[Thm.~4.1]{BDRG04} also cuts $P$ along
hyperplanes spanned by vertex cuts. What (ii) adds is that the bisection's rule for inherited facets admits that
order of cuts. The flip-distance characterization (i) is the new part. In the language of splits, the stacking
triangulation is induced by a compatible system of splits, and \cite[Remark~4.7]{HJ08} observes that such a
triangulation exists iff the polytope is stacked.
\end{remark}

\begin{remark}
One dimension lower, for a convex polygon cut by lines through two of its points, every bisection fills: a chord
of a convex polygon meets it only along the chord, so no area is lost. For lifts of polygons ($k=3$) and higher,
filling is the exception described by Theorem~B. On the moment curve, where the lift is the cyclic polytope
$C(n,k)$, the hull is stacked for $k=3$, and for $k\ge4$ and $n\ge k+2$ never, since $C(n,k)$ is then
$2$-neighborly.
\end{remark}

\section{Zonotopal tilings and plabic graphs}\label{sec:zonotopal}

Let $V=\{v_i=(y_i,1)\}\subset\R^k$ and let $Z_V=\sum_i[0,v_i]$. Following \cite[§3, §6]{GPW19}, a generic height
vector $h$ determines a regular fine zonotopal tiling $\mathcal{T}_h$ of $Z_V$. It has one tile $\Pi_{A,B}$ for
each basis $B$ (a $k$-subset), shifted by $\sum_{a\in A}v_a$, and it is determined by its circuit signature
$\operatorname{sign}\langle h,\alpha(C)\rangle$ \cite[Prop.~6.2]{GPW19}.

\begin{proposition}[Dictionary]\label{prop:dictionary}
For a circuit $C$ with dependency vector $\alpha(C)$ (Cramer's rule), $\langle h,\alpha(C)\rangle=\pm A_C(h)$.
Consequently:
\begin{enumerate}[label=(\alph*)]
\item the secondary hyperplane arrangement of \cite[(6.1)]{GPW19} is the set of walls $\{A_I=0\}$, and the chambers
  of the height space are the regular fine zonotopal tilings of $Z_V$;
\item for each $k$-subset $B$, the set $A$ of $\Pi_{A,B}\in\mathcal{T}_h$ is the set of points lying strictly
  above the hyperplane through $\hat y_B$. That is the pair (split facet, one side) the bisection reads;
\item the tiles with $A=\emptyset$ are the cells of the roof $\up(h)$, and those with $|A|=n-k$ are the cells of
  the floor $\lo(h)$; these are the extreme levels (compare \cite[Remark~2.3]{GPW19}).
\end{enumerate}
Here, as in \cite[Remark~6.4]{GPW19}, $\mathcal{T}_h$ is the projection of the upper boundary of the zonotope of
the lifted vectors $(v_i,h_i)$, and ``above'' refers to the height coordinate.
\end{proposition}
\begin{proofcand}
Cramer's rule writes the dependency of $v_C$ with coefficients equal to signed $k$-minors, so the pairing with
$h$ is the Laplace expansion of $A_C$ along the height row. Parts (b) and (c) follow by reading the circuit
signature at $C=B\cup\{i\}$.
\end{proofcand}

Equivalently, the vertex labels of $\mathcal{T}_h$ at level $\ell$ are the $\ell$-sets of lifted points lying
strictly above a plane, the others strictly below \cite[Definition~7.7 and Proposition~6.2]{GPW19}.

Crossing a facet of the chamber of $h$ in the wall of a circuit $C$ changes $\mathcal{T}_h$ by a flip along $C$
\cite[Def.~5.6, Prop.~6.2]{GPW19}, at level $|A|+1$, where $A$ is the set of points above the flattened circuit
\cite[§5, Lemma~6.5]{GPW19}. A flip need not come from a facet: it may lead to a non-regular tiling. For $k=3$, a
flip at level $\ell$ is a square face of the trivalent plabic graph of the level-$(\ell+1)$ section
\cite[Thm.~7.4]{GPW19}.

\begin{lemma}[Flips of $\mathcal{T}_w$]\label{lem:flipcrit}
If a circuit $Z$ is a flip of $\mathcal{T}_w$, then every $x\notin Z$ lies on the same side of all $k+1$
hyperplanes $\aff(\hat y_{Z\setminus z})$, $z\in Z$.
\end{lemma}
\begin{proofcand}
By \cite[Prop.~5.7]{GPW19}, the $k+1$ tiles of $\mathcal{T}_w$ with bases $Z\setminus z$ have shifts that agree
outside $Z$. By Proposition~\ref{prop:dictionary}(b) the shift of the tile with base $Z\setminus z$, outside $Z$, is
the set of $x\notin Z$ on a fixed side of $\aff(\hat y_{Z\setminus z})$.
\end{proofcand}

\begin{theorem}\label{thm:C}
Let $P$ be stacked with stacking triangulation $S$, $n\ge k+2$. For every $Z\in S$ some $x\notin Z$ lies on
different sides of two of the hyperplanes $\aff(\hat y_{Z\setminus z})$, $z\in Z$. Hence $Z$ is not a flip of
$\mathcal{T}_w$, its wall $\{A_Z=0\}$ is not a facet of the chamber of $w$, and for $k=3$ it is not a square face of
any trivalent section of $\mathcal{T}_w$.
\end{theorem}
\begin{proofcand}
The consequences follow from Lemma~\ref{lem:flipcrit}, from the fact that a facet wall gives a flip, and, for the
last clause, from the converse of \cite[Thm.~7.4]{GPW19} proved at the end. We show the first statement by induction
on $n$.

\emph{$Z$ a cap.} Suppose $Z=v\cup N$ with $v$ in exactly $k$ facets of $\partial P$, namely $Z\setminus u$,
$u\in N$.
\begin{itemize}[leftmargin=2em]
\item The vertex $v$ of $Q$ is used by both $\lo(w)$ and $\up(w)$, so at least one of these facets is lower and at
  least one is upper.
\item Take $x\notin Z$, which exists since $n\ge k+2$. It lies strictly above every lower facet's hyperplane and
  strictly below every upper one's.
\end{itemize}

\emph{General $Z$.} For $n=k+2$ both simplices of $S$ are caps. Otherwise $S$ has at least two leaves, so some
leaf has an apex $v_1\notin Z$, of degree $k$ in $\partial P$. The configuration $y\setminus v_1$ is in convex and
general position. Its lifted hull is stacked with stacking triangulation $S\setminus\{\text{cap of }v_1\}\ni Z$
(Lemma~\ref{lem:cap}). By induction some $x\notin Z$, $x\ne v_1$, witnesses the statement there, and the same $x$
witnesses it for $y$.

\emph{A square face comes from a flip ($k=3$).} Theorem~7.4 of \cite{GPW19} gives the forward direction: a flip of
$\mathcal{T}_w$ at level $\ell$ acts on the level-$(\ell+1)$ section by a square move. The clause about square faces
needs the converse, an available square reconstructs the circuit patch, which we argue from the description of the
sections in \cite[§7.2]{GPW19}. The section at level $s$ is a triangulated plabic tiling. Its vertices are
$s$-sets, adjacent vertices differ by exchanging one element, a white triangle has the corners
$A'\cup\{p\},A'\cup\{q\},A'\cup\{r\}$ with $|A'|=s-1$ and it is the section of a tile $\Pi_{A',\{p,q,r\}}$ of
$\mathcal{T}_w$, and a black triangle has its three corners among the $s$-subsets of an $(s+1)$-set
$A''\cup B''$ and it is the section of a tile $\Pi_{A'',B''}$. A square face of the section's trivalent graph is a vertex $S$ of the
tiling with four triangles around it, alternately white and black. Its neighbours are $S\setminus\{x_i\}\cup\{y_i\}$;
two consecutive neighbours that bound a white triangle share the removed element, and two that bound a black
triangle share the added one. Going round $S$, and writing $A=S\setminus\{x_1,x_2\}$, the neighbours are therefore
$A\cup\{x_2,y_1\}$, $A\cup\{x_2,y_2\}$, $A\cup\{x_1,y_2\}$, $A\cup\{x_1,y_1\}$, for some elements $x_1,x_2,y_1,y_2$
outside $A$. Put $Z=\{x_1,x_2,y_1,y_2\}$. Reading the four triangles as sections of tiles gives the tiles
\[
\Pi_{A\cup x_2,\;Z\setminus x_2},\quad \Pi_{A\cup x_1,\;Z\setminus x_1},\quad
\Pi_{A,\;Z\setminus y_1},\quad \Pi_{A,\;Z\setminus y_2}
\]
of $\mathcal{T}_w$. They have the bases $Z\setminus z$, $z\in Z$, and shifts that agree outside $Z$ and meet $Z$ in $\{z\}$
for $z\in\{x_1,x_2\}$ and in $\emptyset$ for $z\in\{y_1,y_2\}$. By Proposition~\ref{prop:dictionary}(b) the shift of the tile with base
$Z\setminus z$ meets $Z$ in $\{z\}$ exactly when $z$ lies on the fixed side of $\aff(\hat y_{Z\setminus z})$, that is,
by Cramer's rule, when the coefficient of $z$ in the dependency of $Z$ has one fixed sign. So $\{x_1,x_2\}$ is one of the two sign classes
$Z^{\pm}$, and the four tiles are the four tiles of one of the two fine zonotopal tilings of the shifted
zonotope $\sum_{a\in A}v_a+\sum_{z\in Z}[0,v_z]$. Since $\mathcal{T}_w$ contains them, the other fine tiling of that
zonotope is available: $Z$ is a flip of $\mathcal{T}_w$. Thus a square face of any trivalent section whose circuit is $Z$ makes $Z$ a flip of $\mathcal{T}_w$,
which the first statement excludes for every simplex $Z$ of the stacking triangulation.
\end{proofcand}

\begin{remark}[Bipartite plabic graphs]\label{rem:bipartite}
Theorem~C concerns $\mathcal{T}_w$ at the given heights. It does not say that stacking simplices avoid square moves
of the A-regular bipartite plabic graphs of \cite[§2.3]{GPW19}. In fact every leaf cap of $S$ is a flip of
$\lo(w)$ or $\up(w)$ (proof of Theorem~\ref{thm:B}). Take $k=3$. With the convention of
Proposition~\ref{prop:dictionary}, the cells of the roof $\up(w)$ are the tiles with $A=\emptyset$, and its flips are edges of the associahedron
$\widehat\Sigma_{A,1}$ \cite[Thm.~2.2 and Remark~2.3]{GPW19}, which are square moves of the bipartite graphs at
level $2$ \cite[Thm.~2.7]{GPW19}. The cells of the floor $\lo(w)$ are the tiles with $|A|=n-3$, and its flips give
square moves at level $n-2$. In our exact samples ($k=3$), most other stacking
simplices are bipartite square moves too.
\end{remark}

For $k=3$, every level-$\ell$ section has $\ell(n-\ell)+1$ vertices \cite[Theorem~1.2]{Galashin18},
\cite[Section~7.4]{GPW19}, as in every sample below.

\begin{observation}[Sampled]\label{obs:enrichment}
For $k=3$, $n=6,\dots,9$, the round and parabola polygons and $189$ generic height vectors:
\begin{itemize}[leftmargin=2em]
\item $323$ of the $797$ tetrahedra produced by the most-balanced admissible-split rule with
  lexicographic tie-break span a facet of the chamber of $w$ ($41\%$), against $1244$ of the $9502$ circuits
  ($13\%$);
\item none of the $215$ stacking simplices in the stacked samples spans a facet.
\end{itemize}
Facets were decided by a floating-point linear program. Recomputing the bisection with the
least-admissible-split rule in the label order gives the same tetrahedra and counts on all $189$ inputs;
a second floating-point formulation agrees on all $9502$ circuit-facet decisions.
\end{observation}

\section{Neighborly bases}\label{sec:neighborly}

\begin{proposition}\label{prop:D}
If $y$ is $2$-neighborly and $n\ge k+2$, then $P$ is not stacked, and the bisection does not fill. For the
alternating (cyclic) configurations of Lemma~\ref{lem:native} this is the case for every $k\ge5$.
\end{proposition}
\begin{proofcand}
A stacked $k$-polytope on $n$ vertices has $kn-\binom{k+1}{2}$ edges, counting along the stacking. Every edge
of $Q$ lifts to an edge of $P$ (Lemma~\ref{lem:lift-admissible}), so $P$ has at least $\binom n2$ edges. The
difference is $\binom n2-kn+\binom{k+1}2=\tfrac12(n-k)(n-k-1)>0$. The cyclic polytope $C(n,k-1)$ is
$\lfloor(k-1)/2\rfloor$-neighborly, hence $2$-neighborly for $k\ge5$. Since $P$ then has every edge, it is
$2$-neighborly, and this also follows from \cite[Proposition~3.4]{HJ08}: a $2$-neighborly polytope has no split, so already
the first cut of the bisection loses volume.
\end{proofcand}

So on clouds from $\mathrm{Gr}_{>0}(k,n)$, filling is a phenomenon of $k\le4$.

\section{Polygons: \texorpdfstring{$k=3$}{k=3}}\label{sec:k3}

For $k=3$, $Q$ is a convex $n$-gon. For $n\ge4$ every triangle of a triangulation has a side that is a diagonal, so
admissible pairs are pairs of triangulations with no common diagonal (\emph{coprime} pairs). For $n=3$ the only
triangulation shares its triangle with itself. Theorem~A specializes as follows.

\begin{corollary}\label{cor:k3}
Let $n\ge4$. Two triangulations of a convex $n$-gon with no common diagonal are at flip distance exactly $n-3$ iff the
$2$-sphere they form is stacked, i.e.\ a planar $3$-tree.
\end{corollary}

At this dimension the lower bound is elementary: each of the $n-3$ diagonals of $T$ must be flipped away. The
equivalence can also be read from \cite[Lemmas~3 and~5]{STT88}:
\begin{itemize}[leftmargin=2em]
\item Lemma~5 turns a flip path into a ball with at most that many tetrahedra. By the Euler count
  ($\#\text{tetrahedra}=n-3+\#\text{interior edges}$), a simplicial ball with $n-3$ tetrahedra has no interior
  edge, so it is stacked \cite{DattaMurai17,BurtonDattaSpreer22}. Since STT's ball can be degenerate, this route
  is a sketch; Theorem~A covers it.
\item Lemma~3 shows that a flip creating a common diagonal starts a shortest path, which gives the converse by
  peeling degree-$3$ vertices.
\end{itemize}
The octahedron (STT, Fig.~7) is the smallest non-stacked case.

Cleary and Maio \cite{ClearyMaio20} call a coprime pair \emph{difficult} if no flip of either triangulation
creates a diagonal of the other. Call a coprime pair \emph{hereditarily not difficult} if $n\le4$, or if some flip
of one of them creates a common diagonal and, after splitting along it, both smaller pairs are coprime and
hereditarily not difficult. By the occurrence count of the introduction (compare \cite[Lemma~2.2]{Wang24}), on a path of length $n-3$ no
created occurrence is destroyed later, so every flip creates a diagonal of the target. Hence Corollary~\ref{cor:k3}
says: a coprime pair is at distance $n-3$ iff it is stacked iff it is
hereditarily not difficult. In the language of \cite{LiXia25} these are the coprime \emph{trivial} pairs, which
their greedy algorithm recognizes. Heredity is needed: at $n=8$, $1\,872$ ordered coprime pairs are not difficult
but not stacked.

\begin{table}[h]
\centering
\begin{tabular}{lrrrrr}
\toprule
$n$ & 5 & 6 & 7 & 8 & 9\\
\midrule
ordered coprime pairs (OEIS A335729) & 10 & 68 & 546 & 4\,872 & 46\,782\\
stacked (= at distance $n-3$) & 10 & 60 & 392 & 2\,696 & 19\,206\\
difficult \cite{ClearyMaio20} & 0 & 8 & 42 & 304 & 2\,616\\
\bottomrule
\end{tabular}
\caption{Exhaustive counts for $k=3$. The difficult counts reproduce \cite[Table~1]{ClearyMaio20}. Halved, the
stacked counts are $5,30,196,1\,348,9\,603$, the terms $a(4),\dots,a(8)$ of OEIS A265279 (indexed by the number of
leaves $n-1$; Remark~\ref{rem:fourcolour}); the ordered stacked counts are not in the OEIS. Table~\ref{tab:counts}
continues them.}
\end{table}

\begin{remark}[Four-colourings]\label{rem:fourcolour}
A binary tree with $n-1$ leaves is a triangulation of an $n$-gon with a root edge, and a common \emph{parse word} of
two such trees under the grammar $\{0\to12,0\to21,1\to02,1\to20,2\to01,2\to10\}$ is a $3$-edge-colouring of the
glued planar triangulation with every triangle rainbow, read on the polygon's edges. By Tait's correspondence
\cite{Tait1880}, as used in \cite{CRZ12}, these are the proper $4$-colourings of the glued graph up to permuting
the colours. A common diagonal makes the glued graph a $2$-sum, which is never uniquely $4$-colourable, and a
planar $3$-tree is uniquely $4$-colourable. The converse, that a uniquely $4$-colourable planar triangulation is a
planar $3$-tree, is a computer-assisted result of Fowler's thesis \cite[Corollary~1.2.1]{Fowler98}, whose
computation we have not checked; on its standing see \cite[p.~29]{Matsumoto19}. Given that result,
Corollary~\ref{cor:k3} says: two distinct triangulations of an $n$-gon have exactly one common parse word, up to
permuting letters, iff they share no diagonal and are at flip distance $n-3$, so the unordered pairs at minimal
distance are counted by A265279 \cite{OEIS}. Independently of Fowler's result, the two sets agree pair by pair
for $n\le11$. Section~\ref{sec:counting} counts these pairs (Proposition~\ref{prop:parse}).
\end{remark}

For lifts of a polygon, the fraction of heights with a stacked hull falls rapidly in $n$. In our
samples it is between $7\%$ and $20\%$ at $n=8$ and between $0.4\%$ and $4.4\%$ at $n=10$, depending on the
polygon and the height distribution. The cyclic chamber is always stacked for $k=3$, since $C(n,3)$ is a stacked
polytope.

\section{Counting stacked pairs of polygons}\label{sec:counting}

For $n\ge4$ let $s(n)$ be the number of ordered coprime pairs $(T,T')$ of triangulations of the labelled convex
$n$-gon whose glued $2$-sphere ($T$ inside, $T'$ outside) is stacked. By Corollary~\ref{cor:k3}, the case $k=3$ of
Theorem~\ref{thm:B}, $s(n)$ is also the number of ordered coprime pairs at flip distance exactly $n-3$, the least
possible. Table~\ref{tab:counts} gives $s(n)$ for $n\le25$.

In November 2026 Ferudun extended OEIS A265279 with notes \cite{Ferudun26} that count the same pairs, unordered.
They derive the system of Theorem~\ref{thm:main}, a cubic equation for the generating function, a linear recurrence
of order $8$ and the growth constant, and the entry now lists its terms $a(j)$ for $j\le1000$, which equal $s(j+1)/2$
(Section~\ref{sec:computations}). We state the system in our
normalization and add what the entry does not contain: the reading as minimal flip distance above, the
divisibility $n\mid s(n)$ for $n\ge5$, two refinements by the degree of a vertex, a recurrence of order $4$ and its minimality, and the genus of
the curve. In this section $P$, $Q$ and $S$ denote power series, not polytopes or triangulations.

\begin{theorem}[Ferudun {\cite[Section~6]{Ferudun26}}]\label{thm:main}
Let $S(t)=\sum_{n\ge4}s(n)\,t^{n-3}$. Let $P,Q\in t\,\mathbb{Z}[[t]]$ be the unique power series with zero constant
term satisfying
\[
P=t\,(1+4P+3P^2+Q),\qquad Q=t\,(2P+2Q+6P^2+6PQ+2P^3).
\]
Then $S=2P+Q$. Eliminating $Q$,
\[
2t^2(1+2P)^3-t(1+3P)^2+P=0,\qquad S=\frac{P}{t}-1-2P-3P^2 .
\]
\end{theorem}

In the notation of \cite{Ferudun26}, which counts unordered pairs on the $(j+1)$-gon by $x^j$, the series is
$x^2(P+Q/2)=x^2S(x)/2$, and $P$ is the series $u$ of the entry.

\emph{Sketch.} Rooting the glued sphere at the dart $1\to2$ identifies the pairs counted by $s(n)$ with the rooted
planar $3$-trees on $n$ vertices that carry a Hamiltonian cycle $H$ through the root edge. The disk opposite the
root face is a \emph{stacked triangle}: a triangle into which vertices are inserted one at a time, each into a face
and joined to its three corners. The first inserted vertex, the apex, splits it into three stacked triangles. The
edges of $H$ strictly inside a stacked triangle $(x,y,z)$ form nothing (no interior vertex), or a path through all
interior vertices joining two corners (three states, series $P$), or a path from $x$ to $y$ through all interior
vertices and the third corner $z$ (three states, series $Q$); $t$ marks interior vertices. Composing these seven
states at the apex gives the two equations, and the edges of $H$ on the root face give $S=2P+Q$. The case analysis
is in \cite[Section~6]{Ferudun26}.

\begin{corollary}\label{cor:consequences}
\begin{enumerate}[label=(\alph*)]
\item $S$ is algebraic of degree $3$ over $\mathbb{Q}(t)$, with minimal polynomial
  \[
  256t^4S^3+(576t^4-48t^3+3t^2)S^2+(432t^4+12t^3-56t^2+20t-2)S+(108t^4+32t^3-20t^2+4t)=0 .
  \]
\item With $y=t(1+2P)$ the curve of $S$ is $(1+t-3y)^2=(1-2y)(1-2y-4y^2)$, an elliptic curve. So $S$ has no rational
  parametrisation.
\item The numbers $b(m)=s(m+3)$ satisfy the recurrence of Proposition~\ref{prop:rec}, of order $4$ and degree $6$. No recurrence has lower order.
\item $s(n)\sim c\,\gamma^n n^{-3/2}$, where $\gamma=1/\rho=8.778081447050\ldots$ and $\rho$ is the root in $(0,1/5)$ of
  $432t^4+1512t^3-1080t^2+252t-17$; numerically $c=0.00133601086047\ldots$.
\end{enumerate}
\end{corollary}

Parts (a) and (d) are in \cite{Ferudun26} in its normalization: the substitution $S=2S_F/x^2$ turns the polynomial of
(a) into a multiple of the entry's cubic for its series $S_F$, and the entry's constant is $c\gamma/2$.

\begin{proofcand}[Proof of (a) and (b)]
The resultant of the cubic of Theorem~\ref{thm:main} and $tS-P+t+2tP+3tP^2$ with respect to $P$ is $t^3$ times the
polynomial of (a), which is irreducible over $\mathbb{Q}$. Since $S\in\mathbb{Q}(t,P)$ and both $S$ and $P$ have
degree $3$ over $\mathbb{Q}(t)$, the fields $\mathbb{Q}(t,S)$ and $\mathbb{Q}(t,P)$ coincide. The change of variable
$y=t(1+2P)$ turns the cubic into
\[
8y^3-9y^2+6ty-t^2+2y-2t=0\iff (1+t-3y)^2=(1-2y)(1-2y-4y^2).
\]
The right-hand side is a cubic in $y$ with the distinct roots $\tfrac12$ and $\tfrac{-1\pm\sqrt5}{4}$ (discriminant
$320$), so with $u=1+t-3y$ the curve is the elliptic curve $u^2=(1-2y)(1-2y-4y^2)$.
\end{proofcand}

\begin{proposition}\label{prop:rec}
For $b(m)=s(m+3)$ and every $m\ge1$,
\begin{align*}
&17(m+3)(m+4)(m+5)(m+6)(123m^2+547m+332)\,b(m+4)\\
&\quad-6(m+3)(m+4)(m+5)(5166m^3+46221m^2+116647m+66964)\,b(m+3)\\
&\quad+24(m+3)(m+4)(5535m^4+68895m^3+296070m^2+505982m+275284)\,b(m+2)\\
&\quad-12(m+3)(m+5)(15498m^4+154161m^3+525849m^2+755518m+392872)\,b(m+1)\\
&\quad-48(m+4)(m+5)(3m+1)(3m+2)(123m^2+793m+1002)\,b(m)=0 .
\end{align*}
This recurrence has the least order. No nonzero recurrence $\sum_{j=0}^{r}q_j(m)\,b(m+j)=0$ with polynomial
coefficients that holds for all large $m$ has order $r\le3$, whatever the degrees of the $q_j$. Every such
recurrence of order $4$ is $h(m)$ times the one above, for a polynomial $h$. So at order $4$ the degree $6$ is the
least possible, and the recurrence is unique up to a constant factor.
\end{proposition}
\begin{proofcand}
Let $p_i(m)$ be the coefficient of $b(m+i)$ and $\theta=t\,d/dt$. Apply the operator $\sum_i t^{4-i}p_i(\theta-i)$
to $S$ and reduce
modulo the minimal polynomial of $S$ (derivatives of $S$ are rational in $t$ and $S$ by implicit differentiation). The
result has no term in $S$ and is the polynomial $144t^2(10020t^2+12104t+3737)$, which affects only the coefficients of
$t^0,\dots,t^4$, outside the range $m\ge1$.

\emph{No recurrence of order at most $3$.} Suppose that $\sum_{j=0}^{r}q_j(m)\,b(m+j)=0$ for all $m\ge m_0$, with
polynomials $q_j$ not all zero. We may take their coefficients rational: for fixed $m_0$ and fixed degrees the
equations on these coefficients have rational entries, so a nonzero solution gives a nonzero rational one. Put
$b(m)=0$ for $m\le0$, let $F(t,S)$ be the polynomial of Corollary~\ref{cor:consequences}(a) and
$L=\sum_{j=0}^{r}t^{r-j}q_j(\theta-j)$.
\begin{itemize}[leftmargin=2em]
\item The coefficient of $t^{M+r}$ in $LS$ is $\sum_j q_j(M)\,b(M+j)$, so $LS$ is a polynomial $R(t)$.
\item By implicit differentiation, $LS-R=E(t,S)$ for a rational function $E$ over $\mathbb{Q}$. Since $F$ is
  irreducible, the numerator of $E$, which vanishes at $S$, is divisible by $F$. Derivatives of every local analytic
  branch $\sigma$ of the root of $F$ are given by the same rational functions. So $L\sigma=R$ for every branch, on
  any disc where the three roots of $F(t,\cdot)$ are distinct.
\item The discriminant of $F$ in $S$ is
  \[
  -4t^4(128t^3+222t^2-84t+11)^2(432t^4+1512t^3-1080t^2+252t-17).
  \]
  The quartic factor has four distinct roots (its discriminant is nonzero), none of them $0$ or a root of the
  cubic factor. Let $t_0$ be one of them. The leading coefficient $256t^4$ of $F$ is nonzero at $t_0$, so the
  roots of $F(t,\cdot)$ stay bounded near $t_0$. If every branch returned to itself around a small circle about
  $t_0$, the three branches would be bounded and single-valued on a punctured disc, hence holomorphic at $t_0$.
  Then the discriminant, $(256t^4)^4\prod_{i<j}(\sigma_i-\sigma_j)^2$, would vanish to even order at $t_0$. It
  vanishes to order $1$. So some branch does not return to itself around $t_0$.
\item Let $D=\max_j\deg q_j$ and let $c_j$ be the coefficient of $m^D$ in $q_j$. Since
  $\theta^i=t^i(d/dt)^i+{}$(terms of lower order), the coefficient of $(d/dt)^D$ in $L$ is $t^Dc(t)$ with
  $c(t)=\sum_j c_jt^{r-j}$, a nonzero polynomial of degree at most $r$.
\item If $c(t_0)\ne0$, then $t_0$ is an ordinary point of the equation $Ly=R$. Take a disc $U$ about $t_0$ that
  contains no zero of $t\,c(t)$ and no other zero of the discriminant. Then every solution near a point of $U$ extends to a holomorphic solution on $U$ (Cauchy's theorem for linear
  equations; for $D=0$ the only solution is $R/c$). Each branch of $S$ on $U\setminus\{t_0\}$ is such a solution,
  so it returns to itself around $t_0$, contrary to the previous step.
\end{itemize}
Hence $c$ vanishes at the four roots of the quartic, so $r\ge\deg c\ge4$. For the recurrence above, $D=6$ and
$c(t)=-123(432t^4+1512t^3-1080t^2+252t-17)$.

\emph{Order $4$.} Let $r=4$. The recurrence with coefficients $p_4q_j-q_4p_j$, $0\le j\le3$, has order at most $3$,
so these coefficients vanish, and $q_j=hp_j$ for every $j$ with $h=q_4/p_4$. The polynomials $p_0,\dots,p_4$ have no
common factor, so the denominator of $h$ in lowest terms divides every $p_j$ and is constant. Hence $h$ is a
polynomial, and $\deg q_j\ge6$ for some $j$ unless $q=0$.
\end{proofcand}

\begin{proposition}\label{prop:asym}
$s(n)\sim c\,\gamma^nn^{-3/2}$ with $\gamma=1/\rho$ as in Corollary~\ref{cor:consequences}(d).
\end{proposition}
\begin{proofcand}
On the branch through the origin, $t=3y-1+\sqrt{(1-2y)(1-2y-4y^2)}$, with $t(0)=0$ and $t'(0)=1$. The function $t(y)$
increases on $[0,y^\ast]$, where $y^\ast=0.20526008341\ldots$ is its critical point (a root of
$144y^4-72y^3-48y^2+36y-5$), and $\rho=t(y^\ast)$. So $y(t)$, hence $P$ and $S$, is analytic on $[0,\rho)$ with a
square-root singularity at $\rho$, since $t''(y^\ast)=-8.1779\ldots\neq0$ and $dS/dy=19.192\ldots\neq0$ there. A branch
of $S$ can be singular only at a root of the discriminant of the minimal polynomial or of its leading coefficient.
Apart from $t=0$, where $S$ is the given power series, and from $\rho$, all of these roots have modulus greater than
$0.2$. So $S$ continues analytically to the disk $|t|<0.2$ slit along $[\rho,0.2)$, and $\rho$ is its only singularity
on $|t|=\rho$. The transfer theorem \cite[Ch.~VI]{FlajoletSedgewick09} gives
$[t^{n-3}]S\sim K\rho^{-(n-3)}(n-3)^{-3/2}/(2\sqrt\pi)$, where $S(t)=S(\rho)-K\sqrt{1-t/\rho}+O(1-t/\rho)$, so
$c=K\rho^3/(2\sqrt\pi)$.
\end{proofcand}

Numerically $K=3.20341893927\ldots$ and $c=0.0013360108604693\ldots$, from the singular expansion; Richardson
extrapolation of the terms agrees to about nine significant digits.

A planar $3$-tree on $n\ge4$ vertices bounds a stacked $3$-ball, its \emph{stacking ball}, whose $n-3$ tetrahedra are
glued along triangles so that their adjacency graph is a tree. Every edge lies in a tetrahedron, and the tetrahedra
are exactly the copies of $K_4$ in the graph, so every automorphism permutes them.

\begin{proposition}\label{prop:div}
For every $n\ge5$, $n$ divides $s(n)$.
\end{proposition}
\begin{proofcand}
Let the rotation $r:i\mapsto i+1$ act on stacked coprime pairs; then $s(n)$ is a sum of orbit sizes $n/|\mathrm{Stab}|$.
\begin{itemize}[leftmargin=2em]
\item \emph{Stabilisers have order at most $2$.} Draw $T$ on the regular $n$-gon. A rotation $r^k\neq1$ fixing $(T,T')$
  fixes the centre, which lies in the interior of a cell of $T$ that $r^k$ maps to itself: a triangle, so $r^k$ has
  order $3$, or a diameter, so $r^k$ is the half-turn $\sigma$. Order $3$ is impossible: the fixed triangle is a face of
  the sphere and lies in exactly one tetrahedron of the stacking ball, so that tetrahedron and its fourth vertex are
  fixed, while $r^k$ fixes no vertex.
\item \emph{The symmetric orbits come in pairs.} The reflection $i\mapsto-i$ maps $\sigma$-fixed stacked pairs to such
  pairs and permutes the $\sigma$-symmetric orbits. It fixes one of them only if some reflection $\phi$ fixes a
  $\sigma$-fixed pair $(T,T')$, which does not happen for $n\ge5$:
  \begin{itemize}[leftmargin=1.5em]
  \item The centre lies in a cell of $T$ fixed by $\sigma$, which cannot be a triangle, since an involution of three
    vertices fixes one. So $T$ contains a diameter $e=ab$, and likewise $T'$ a diameter $e'=cd$. An edge that $\sigma$
    maps to itself with its ends swapped is a diameter; no side is one, and a triangulation contains at most one. So
    $e$ and $e'$ are the only such edges.
  \item $\sigma$ fixes exactly one tetrahedron $\tau$ of the stacking ball. An automorphism of a tree fixes a node or an
    edge; a fixed edge here is a fixed triangle, on which an involution without fixed vertices cannot act; and two
    fixed nodes would fix the edges between them.
  \item $\sigma$ acts on $\tau$ as a double transposition, whose two swapped pairs are edges mapped to themselves with
    their ends swapped. So $\tau=\{a,b,c,d\}$.
  \item Reflections commute with $\sigma$, so $\phi$ maps $\tau$ to itself and preserves $e$ and $e'$. One of $\phi$ and
    $\sigma\phi$, call it $\phi_1$, fixes $a$ and $b$; then $\phi_2=\sigma\phi_1$ fixes $c$ and $d$, and both fix $(T,T')$.
    Their axes are perpendicular, so $4\mid n$, and as $n\ge8$ the four arcs of the $n$-cycle between consecutive points
    of $\tau$ have length $n/4\ge2$.
  \item Removing $\tau$ splits the stacking ball into sub-balls hanging off the faces of $\tau$, and a vertex outside $\tau$
    is adjacent only to vertices of its own sub-ball and of that sub-ball's base face. So the interior vertices of
    the arc from $a$ to $c$ lie in one sub-ball, whose base face contains $a$ and $c$: it is $abc$ or $acd$.
  \item If it is $abc$, then $\phi_2$ fixes $c$ and swaps $a$ and $b$, so it fixes the face $abc$, the tetrahedron of the
    sub-ball glued to it, and that tetrahedron's fourth vertex, which is not in $\tau$. But $\phi_2$ fixes only $c$ and
    $d$. If it is $acd$, the same argument applies to $\phi_1$.
  \end{itemize}
\end{itemize}
So $s(n)=n\cdot\#\{\text{free orbits}\}+\tfrac n2\cdot\#\{\text{symmetric orbits}\}$ with an even number of symmetric orbits.
\end{proofcand}

\begin{proposition}\label{prop:refine}
Among the pairs counted by $s(n)$, $n\ge5$:
\begin{enumerate}[label=(\alph*)]
\item those in which vertex $1$ has degree $3$ number $2\,s(n-1)$;
\item those in which vertex $1$ has degree $n-1$ number $\binom{2(n-3)}{n-3}$.
\end{enumerate}
\end{proposition}
\begin{proofcand}
(a) If vertex $1$ has degree $3$, its neighbours are $2$, $n$ and one more vertex $w$; on one side it is the ear
$(n,1,2)$, on the other it carries the single diagonal $(1,w)$. Deleting it leaves a stacked coprime pair on the
$(n-1)$-gon $2,\dots,n$, in which $(n,2)$ is a side. Conversely, a vertex can be inserted on the side $(n,2)$ of such a
pair into the adjacent face of either triangulation: two choices, each inverse to the deletion.

(b) If vertex $1$ has full degree, deleting it leaves a triangulated $(n-1)$-gon $L$, and the sphere is the cone
from $1$ over the boundary of $L$, together with $L$. Every such sphere is stacked (an ear of $L$ has degree
$3$). The boundary cycle $1,2,\dots,n$ of the polygon contains the path $2-3-\cdots-n$, which therefore lies in $L$. So
$L$ is a spine polygon in the sense of Theorem~\ref{thm:E}, and each such $L$ gives two ordered pairs, which are swaps
of each other. On $m+2$ vertices there are $\binom{2m-1}{m-1}$ spine polygons (Theorem~\ref{thm:E}(c)); with $m=n-3$
this gives $\binom{2m}{m}$ pairs.
\end{proofcand}
In Theorem~\ref{thm:E} the same polygons count the stacked pairs on $C(n+1,3)$, as cones from the two ends of the
moment curve; here they appear as cones from a single vertex of a polygon.

\begin{proposition}\label{prop:parse}
Assume that every uniquely $4$-colourable planar triangulation is a planar $3$-tree, as stated in Fowler's
thesis \cite[Corollary~1.2.1]{Fowler98}. Then for $n\ge4$, $s(n)/2$ equals the number of unordered pairs of
distinct binary trees with $n-1$ leaves that have exactly one common parse word, up to permuting the three letters,
under the grammar $G=\{0\to12,\,0\to21,\,1\to02,\,1\to20,\,2\to01,\,2\to10\}$. That is, $s(n)/2=a(n-1)$ for OEIS
A265279.
\end{proposition}

This is Remark~\ref{rem:fourcolour} as a count; the hypothesis and its standing are discussed there. Common parse
words of two trees come in orbits of size $6$ under permuting the letters, so A265279 counts them up to that
symmetry. Independently of the hypothesis, $s(n)/2$ agrees with the ten terms of A265279 computed from the
parse-word definition ($n=4,\dots,13$), and run to $n=1001$ the system of Theorem~\ref{thm:main} reproduces every
term of the extended entry (Section~\ref{sec:computations}).

\begin{proofcand}
A binary tree with $n-1$ leaves is a triangulation of the $n$-gon with root side $(1,n)$: its internal nodes are the
triangles and its leaves the sides $(i,i+1)$.
\begin{itemize}[leftmargin=2em]
\item \emph{Parse words are rainbow labellings.} A parse word labels the leaves by $\{0,1,2\}$ and extends to a
  labelling of all edges of the triangulation in which every triangle carries three distinct labels.
\item \emph{Common parse words are Tait colourings.} Identify the labels with the non-zero elements of
  $\mathbb{Z}_2^2$. In a rainbow labelling the root label is the sum of the leaf labels, so it is the same for both
  trees. Hence a common parse word of $T$ and $T'$ is an edge labelling of the glued sphere with every face rainbow.
\item \emph{Tait colourings are $4$-colourings} \cite{Tait1880,CRZ12}. Colouring an edge $uv$ by $\kappa(u)+\kappa(v)$
  turns a proper vertex colouring $\kappa$ with values in $\mathbb{Z}_2^2$ into a rainbow edge labelling. Conversely,
  every rainbow labelling arises from exactly four vertex colourings: fix $\kappa$ at one vertex and add the labels
  along paths, which is consistent because the labels of every triangle sum to zero and the sphere is simply
  connected. Permutations of the three letters, and of the four colours when at least three are used, act freely. So
  the number of common parse words up to permuting letters is the number of proper $4$-colourings divided by $24$, and
  ``exactly one'' means ``uniquely $4$-colourable''.
\item \emph{Shared diagonals.} If $T$ and $T'$ share a diagonal, the glued graph is a $2$-sum along that edge. Its
  number of $4$-colourings is $c_1c_2/12$ with $24\mid c_i$, which is $0$ or a multiple of $48$, never $24$.
\item \emph{Coprime pairs.} A stacked sphere is uniquely $4$-colourable, since each vertex added by stacking sees three
  distinct colours. The converse, that a uniquely $4$-colourable glued sphere is stacked, is the hypothesis; no
  other step uses it.
\end{itemize}
So the unordered pairs with exactly one common parse word are the unordered stacked coprime pairs, and $T\neq T'$
holds automatically.
\end{proofcand}

\begin{table}[h]
\centering
\small
\begin{tabular}{rr@{\qquad}rr@{\qquad}rr}
\toprule
$n$ & $s(n)$ & $n$ & $s(n)$ & $n$ & $s(n)$\\
\midrule
4 & 2 & 12 & 7\,939\,896 & 19 & 15\,020\,366\,383\,432\\
5 & 10 & 13 & 60\,980\,868 & 20 & 121\,440\,884\,464\,600\\
6 & 60 & 14 & 473\,513\,208 & 21 & 986\,068\,033\,617\,660\\
7 & 392 & 15 & 3\,711\,121\,680 & 22 & 8\,037\,529\,519\,162\,440\\
8 & 2\,696 & 16 & 29\,318\,569\,872 & 23 & 65\,743\,713\,165\,867\,120\\
9 & 19\,206 & 17 & 233\,232\,008\,334 & 24 & 539\,467\,588\,947\,934\,320\\
10 & 140\,420 & 18 & 1\,866\,678\,871\,572 & 25 & 4\,439\,531\,535\,119\,898\,300\\
11 & 1\,047\,464 & & & & \\
\bottomrule
\end{tabular}
\caption{Ordered stacked coprime pairs of the $n$-gon, equivalently ordered coprime pairs at flip distance $n-3$.
Halved, the terms for $n=4,\dots,13$ are the ten terms of OEIS A265279 computed from its definition.}
\label{tab:counts}
\end{table}

\section{The cyclic polytope \texorpdfstring{$C(n,3)$: $k=4$}{C(n,3): k=4}}\label{sec:k4}

We now take $k=4$ and $y=C(n,3)$, whose combinatorics is that of the projected configurations $y$ from $\mathrm{Gr}_{>0}(4,n)$ in Lemma~\ref{lem:native}, and describe
all admissible pairs at the minimal distance $n-4$. Label the points of $C(n,3)$ by $1,\dots,n$ along the moment curve. Its boundary edges include $\{1,j\}$ and
$\{j,n\}$ for all $j$ (Gale evenness), so $1$ and $n$ are adjacent to every vertex in any glued complex
$T\cup T'$.

\begin{theorem}\label{thm:E}
Let $n\ge5$ and $m=n-4$.
\begin{enumerate}[label=(\alph*)]
\item An admissible pair $(T,T')$ of triangulations of $C(n,3)$ with $T\cup T'$ stacked has stacking ball
  $B=\{1,n\}*L$, where $L$ is a triangulated polygon on $\{2,\dots,n-1\}$ whose edges contain the path
  $2-3-\cdots-(n-1)$ (a \emph{spine polygon}).
\item Conversely, every spine polygon $L$ gives exactly two such ordered pairs, which are swaps of each other.
\item There are $\binom{2m-1}{m-1}$ spine polygons, hence $\binom{2m}{m}$ ordered pairs.
\end{enumerate}
\end{theorem}
\begin{proofcand}
\begin{enumerate}[label=(\alph*)]
\item A stacked ball is peeled at vertices of degree $4$. Vertices of full degree $n-1$ are never peeled
  (for $n>5$) and lie in every peeled simplex and in the last one. So every simplex contains $1$ and $n$. The
  link of the edge $1n$ is a stacked $2$-ball, i.e.\ a triangulated polygon. The boundary edges $\{i,i+1\}$ of
  $C(n,3)$ must be edges of $T\cup T'$.
\item Each simplex $\sigma$ of $B$ is a circuit. By the proof of Theorem~\ref{thm:B}, its facets on $\partial B$ that
  lie in $T$ form part of one side of $\sigma$, and those in $T'$ part of the other. A face $\{1,n\}\cup e$ shared by
  two simplices of $B$ lies on the $T$-side of one and on the $T'$-side of the other. The dual graph of $L$ is a
  tree, so the choice at one simplex propagates: there are exactly two assignments.
  \begin{itemize}[leftmargin=1.5em]
  \item That each gives triangulations goes by induction on the number of triangles of $L$, peeling an ear. An ear $x$
    of $L$ lies in one triangle $\tau_x$, and the spine edges at $x$ are edges of $L$, so $\tau_x=\{x-1,x,x+1\}$ for
    an interior $x$, $\tau_x=\{2,3,y\}$ for $x=2$ and $\tau_x=\{y,n-2,n-1\}$ for $x=n-1$. Put
    $Z=\{1,n\}\cup\tau_x$, $\Delta=Z\setminus x$, the cell on $\{1,n\}$ and the edge $e$ of $\tau_x$ opposite $x$,
    and let $\tilde L=L\setminus x$, a triangulated polygon whose spine is the spine with $x$ skipped and whose
    boundary contains $e$. The points other than $x$ lie on the moment curve again, so the pairs for $\tilde L$ are
    those of $C(n-1,3)$ after relabelling.
  \item The circuit $Z$ has alternating signs along the moment curve, so its sides are read off from $Z^{\pm}$.
    \begin{itemize}[leftmargin=1.5em]
    \item Interior ear: $Z=(1,x-1,x,x+1,n)$, $Z^+=\{1,x,n\}$. The sides are
      $\{1,x-1,x,x+1\}$, $\{x-1,x,x+1,n\}$, $\Delta=\{1,x-1,x+1,n\}$, and $\{1,x,x+1,n\}$, $\{1,x-1,x,n\}$.
    \item $x=2$: $Z=(1,2,3,y,n)$, $Z^+=\{1,3,n\}$. The sides are $\Delta=\{1,3,y,n\}$, $\{1,2,3,n\}$, and
      $\{2,3,y,n\}$, $\{1,2,y,n\}$, $\{1,2,3,y\}$.
    \item $x=n-1$: $Z=(1,y,n-2,n-1,n)$, $Z^+=\{1,n-2,n\}$. The sides are $\Delta=\{1,y,n-2,n\}$,
      $\{1,n-2,n-1,n\}$, and $\{y,n-2,n-1,n\}$, $\{1,y,n-1,n\}$, $\{1,y,n-2,n-1\}$.
    \end{itemize}
    In every case all cells of $Z$ except $\Delta$ contain $x$. Call $S_\Delta$ the side that contains $\Delta$ and $S_0$ the other.
  \item The cells of $S_\Delta\setminus\Delta$ are the tetrahedra over the facets of $\conv(y\setminus x)$ that are
    visible from $x$: $\{1,x-1,x+1\}$ and $\{x-1,x+1,n\}$ for an interior $x$, and the single facet $\{1,3,n\}$ for $x=2$,
    $\{1,n-2,n\}$ for $x=n-1$ (Gale evenness). So for a triangulation $\tilde P$ of $\conv(y\setminus x)$, the set
    $\tilde P\cup(S_\Delta\setminus\Delta)$ is a triangulation of $\conv(y)$, the ``placement of $x$''. If moreover
    $\Delta\in\tilde P$, then the placement contains the whole side $S_\Delta$, and the flip along $Z$ gives
    $(\tilde P\setminus\Delta)\cup S_0$, again a triangulation of $\conv(y)$.
  \item Now let $(\tilde T,\tilde T')$ be a pair for $\tilde L$. The cell $\Delta=\{1,n\}\cup e$ lies in exactly one of
    them, say $\tilde P_a$, since $e$ is a boundary edge of $\tilde L$; call the other $\tilde P_b$. Put
    $P_a=(\tilde P_a\setminus\Delta)\cup S_0$ (``place $x$, then flip along $Z$'') and
    $P_b=\tilde P_b\cup(S_\Delta\setminus\Delta)$ (``place $x$''). Both are triangulations by the previous item. Their
    union is $(\tilde T\cup\tilde T')\setminus\Delta$ together with $S_0$ and $S_\Delta\setminus\Delta$, that is, the cells of
    $\partial(\tilde B\cup\sigma_x)$ with $\sigma_x=Z$, since $\Delta$ becomes interior. Conversely a pair for $L$
    reduces to one for $\tilde L$ by deleting these cells and inserting $\Delta$ on the side of $S_0$. This is
    the exact statement checked in Section~\ref{sec:computations}.
  \item Admissibility follows because the union is a sphere.
  \end{itemize}
\item A spine is a non-crossing Hamiltonian path in the boundary polygon of $L$. So each interior spine vertex
  lies on an ``up'' or ``down'' chain, up to reflection. The spine edges joining the chains cut the polygon into
  one $(r+2)$-gon per maximal run of length $r$. Hence
  \[
  \#\{L\}=\sum_{(r_1,\dots,r_q)\models m}\ \prod_j \Cat(r_j),
  \qquad
  \sum_m\#\{L\}x^m=\frac{1}{2-C(x)}-1=\frac{1}{2}\Bigl(\frac{1}{\sqrt{1-4x}}-1\Bigr),
  \]
  with $C(x)$ the Catalan series (compare OEIS A088218, the INVERT transform of the Catalan numbers). The identity
  follows from $2-C=s(1-s)/(2x)$ and $4x=1-s^2$, where $s=\sqrt{1-4x}$.
\end{enumerate}
\end{proofcand}

Triangulations of cyclic $3$-polytopes have been described by graphs containing the Hamiltonian path
$1,\dots,n$ \cite{FroeseRenken}; the spine polygons are the same structure, for pairs.

\begin{theorem}[A bijection with the cyclohedron]\label{thm:bij}
For $c=3,\dots,n-2$ let $\tau_c=\{b<c<d\}$ be the triangle of $L$ with middle vertex $c$; each interior spine
vertex is the middle of exactly one triangle. The following maps compose to a bijection from ordered stacked
pairs $(T,T')$ on $C(n,3)$ to centrally symmetric triangulations of a $(2m+2)$-gon.
\begin{enumerate}[label=(\arabic*)]
\item Record $+$ if the cell $\{b,c,d,n\}$ lies in $T$, and $-$ if it lies in $T'$. It is a boundary cell of the
  stacking ball $\{1,n\}*L$, as is $\{1,b,c,d\}$, and the two lie in the same member of the pair. The resulting word
  is the chain assignment of $L$, up to a global swap.
\item Replace each maximal run $i+1,\dots,j$ of length $r=j-i$ by the Dyck path of its region's triangulation: the
  region is the $(r+2)$-gon $i,i+1,\dots,j+1$ of $L$, and we use the bijection between triangulations of an
  $(r+2)$-gon and Dyck paths of semilength $r$ through the root edge $\{i,j+1\}$. The path goes above the axis for
  $+$ and is reflected below for $-$. This gives a bridge of length $2m$ whose
  above-semilength $c$ is the number of $+$ signs.
\item Apply the first-return map
  \[
  \psi(UXDR)=UXD\,\psi(R),\qquad \psi(D\bar XU R)=U\,\psi(R)\,D\,X,
  \]
  where $\bar X$ is the reflection of the Dyck path $X$, onto Dyck paths of semilength $m$. It is bijective for
  each fixed $c$, by induction on the first-return decomposition; it is a bijective form of the Chung--Feller
  theorem \cite{ChungFeller49}, in the spirit of \cite{Hodges55,Chen08}. Its inverse is short. Fix $c$, the number of
  up-steps of the bridge above the axis. Write a Dyck path $P=UADB$ in first-return form and let $a$ be the semilength
  of $A$. If $c>a$, the preimage is $U\,A\,D\,\psi_{c-a-1}^{-1}(B)$. If $c\le a$, it is
  $D\,\bar B\,U\,\psi_{c}^{-1}(A)$. Here the first case is a bridge with a first step $U$ and above-count
  $(a+1)+c(R)$, and the second a bridge with a first step $D$ and above-count $c(R)$ with $|R|=a$, so $c>a$ exactly
  separates them, and the recursion ends at the empty path with $c=0$.
\item Send $(c,\text{Dyck path})$ to the centrally symmetric triangulation whose diameter is $\{c,c+m+1\}$ and
  whose half is triangulated by the Dyck path.
\end{enumerate}
The diameter position equals the number of tetrahedra of $T$ that avoid the vertex $n$. By the Chung--Feller
theorem, this statistic takes each value $0,\dots,m$ exactly $\Cat(m)$ times.
\end{theorem}
\begin{proofcand}
Let $B=\{1,n\}*L$ be the stacking ball of Theorem~\ref{thm:E}(a). Its boundary cells are $\{1\}\cup\tau$ and
$\{n\}\cup\tau$ for the triangles $\tau$ of $L$ and $\{1,n\}\cup e$ for the boundary edges $e$ of $L$. Its interior
$3$-faces are the $\{1,n\}\cup e$ for the interior edges $e$ of $L$. The cells of $T\cup T'$ that contain $1$ and not $n$
are the $\{1\}\cup\tau$, so $T\cup T'$ determines $L$. For each $3\le c\le n-2$, the link of $c$ in the triangulated polygon is a path containing $c-1$ and $c+1$. Along this path some edge therefore joins a label below $c$ to one above $c$, giving a triangle with middle vertex $c$. There are $n-4$ triangles and $n-4$ such labels, so each occurs exactly once. We now show that step (1) is well defined and gives the
chain assignment. This is a local argument on the simplices of $B$; the bridges enter only afterwards.

\emph{Consumed sides.} By Theorem~\ref{thm:B} there is a flip path of length $n-4$ from $T$ to $T'$. By the proof of
its equality case, the label complex of this path is a stacking ball of $T\cup T'$, and by Theorem~\ref{thm:E}(a) and
the previous paragraph it is $B$. So every simplex $\sigma$ of $B$ is flipped exactly once. Call $C(\sigma)$ the side
of $\sigma$ that its flip consumes. Every $3$-face of $B$ has a single occurrence.
\begin{itemize}[leftmargin=2em]
\item A facet of $\sigma$ on $\partial B$ lies in $C(\sigma)$ iff it is a cell of $T$. Indeed its occurrence is
  either consumed, and then it belongs to $T$, or produced, and then it survives into $T'$.
\item An interior $3$-face of $B$ lies in exactly two simplices. Its occurrence is produced by one of them and
  consumed by the other, so it lies in the consumed side of exactly one of the two.
\end{itemize}

\emph{Step (1) is well defined.} Let $\tau_c=\{b<c<d\}$ and $\sigma_c=\{1,b,c,d,n\}$. Signs alternate along the
moment curve, so $\sigma_c^+=\{1,c,n\}$. The \emph{$3$-side} of $\sigma_c$ is $\{bcdn,1bdn,1bcd\}$ and its
\emph{$2$-side} is $\{1cdn,1bcn\}$. The cells $bcdn$ and $1bcd$ lie on $\partial B$ and both in the $3$-side. So both
lie in $T$ if $C(\sigma_c)$ is the $3$-side, and both lie in $T'$ otherwise. Thus step (1) records $+$ exactly when
$C(\sigma_c)$ is the $3$-side. The third cell $1bdn$ of the $3$-side lies on $\partial B$ only when $bd$ is a boundary
edge of $L$; otherwise it is interior and belongs to neither $T$ nor $T'$. For example, for $n=6$, $L=\{234,245\}$,
$T=\{1234,2346,1245,2456,1256\}$ and $T'=\{1346,1236,1456\}$, the $3$-side $\{1234,2346,1246\}$ of $\sigma_3$ lies in
neither member. So the whole side cannot be tested.

\emph{Third vertices between.} Let $uv$, $u<v$, be an interior edge of $L$, and let $x$ and $x'$ be the third
vertices of its two triangles. If $v=u+1$, neither lies strictly between $u$ and $v$. If $v\ge u+2$, exactly one does.
To see this, note that the spine path $u,u+1,\dots,v$ and the edge $uv$ are edges of $L$, so they form a cycle $\gamma$
without crossings. Its inner vertices $u+1,\dots,v-1$ lie on one side of $uv$, and on that side $\gamma$ bounds a
region of the disk $|L|$. The triangle of $L$ on that side of $uv$ lies in this region. Every vertex of $L$ lies on the
boundary of $|L|$, so a vertex in the region lies on $\gamma$. Hence the third vertex of that triangle is one of
$u+1,\dots,v-1$. The other triangle lies on the other side, which contains none of them.

\emph{Signs across an edge.} With $uv$ as above, the cell $F=\{1,u,v,n\}$ is interior to $B$. It lies in the
$3$-side of the circuit of a triangle containing $uv$ exactly when the third vertex of that triangle is its middle
vertex, that is, lies between $u$ and $v$. By the consumed-sides property, $F$ is consumed by exactly one of its two
simplices.
\begin{itemize}[leftmargin=2em]
\item If $v\ge u+2$, then $F$ lies in the $3$-side of one simplex and the $2$-side of the other. Then $C$ of both
  simplices is the $3$-side, or $C$ of both is the $2$-side, so the two signs agree.
\item If $v=u+1$, then $F$ lies in the $2$-side of both simplices, and exactly one of them consumes its $2$-side. So
  the two signs are opposite.
\end{itemize}

\emph{Chains and regions.} For every $i$ the spine vertices $2,\dots,i$ form an arc of the boundary of $L$. If $i+1$
did not extend this arc at one end, the edge $\{i,i+1\}$ would separate two vertices that the rest of the spine
must visit, without returning to $i$ or $i+1$ or crossing that edge. So the boundary of $L$ reads $2$, the up chain in
increasing order, $n-1$, and the down chain in decreasing order. A spine edge $\{c,c+1\}$ with $3\le c\le n-3$ is
therefore a boundary edge when $c$ and $c+1$ lie on the same chain, and an interior edge, a \emph{seam}, otherwise.
Let $i+1,\dots,j$ be a maximal run, with $i=2$ for the first run and $j+1=n-1$ for the last. The vertices $i$ and
$j+1$ lie on the other chain, or are $2$ or $n-1$, and no vertex between them lies on that chain, so $\{i,j+1\}$ is a
boundary edge. The cycle $i,i+1,\dots,j+1,i$ consists of edges of $L$, and it bounds an $(r+2)$-gon with $r=j-i$. The
triangles of $L$ in it have all their vertices in $\{i,\dots,j+1\}$, so their middle vertices lie in the run. Each
interior spine vertex is the middle of exactly one triangle. So the triangles in this $(r+2)$-gon are the $\tau_c$ for
$c$ in the run, and these regions tile $L$. No spine edge is interior to a region, so by the previous paragraph the
sign is constant on each region. It changes across each seam, which is shared by the regions of two consecutive
runs. The chain changes at the same places, so the word of step (1) is the chain assignment up to a global swap.

\emph{The bijection.} The cells of $T\cup T'$ that avoid $n$ are the $\{1\}\cup\tau_c$, and $\{1\}\cup\tau_c\in T$
exactly when the sign at $c$ is $+$. So the number of $+$ signs is the number of tetrahedra of $T$ avoiding $n$.
Exchanging $T$ and $T'$ reverses every sign. By Theorem~\ref{thm:E}(b), the ordered pairs are therefore in bijection
with the pairs ($L$, one of the two signed chain words). By the proof of Theorem~\ref{thm:E}(c), $L$ amounts to its
run lengths together with a triangulation of each region. A bridge factors uniquely into maximal pieces that stay
weakly above or weakly below the axis. These pieces alternate, and each is a Dyck path or a reflected one. So
step (2) is a bijection onto bridges of length $2m$, with above-semilength $c$ equal to the number of $+$ signs.
Step (3) is bijective for each $c$, as stated. In step (4), a centrally symmetric triangulation of the $(2m+2)$-gon
contains exactly one diameter: the centre cannot lie inside a triangle, which would then be its own image, so it
lies on an edge, which is a diameter, and two diameters cross. There are $m+1$ choices
of the diameter, and the half on one side is an arbitrary triangulation of an $(m+2)$-gon. So step (4) is a
bijection, and the diameter position $c$ is the number of tetrahedra of $T$ avoiding $n$. The Chung--Feller theorem
gives the equidistribution.
\end{proofcand}

\begin{remark}
Both sides are type-$B$ Catalan objects. The coincidence of counts between stacked pairs on $C(n,3)$ and the
cyclohedron is explained at the level of the statistic, not only of the cardinality. Another bijection between
bridges and centrally symmetric triangulations is \cite[Thm.~8.7]{EHR18}; we have not compared it with steps
(3)--(4).
\end{remark}

\begin{proposition}[the lexicographic rule never fills a cyclic lift]\label{prop:lexnofill}
Let $y_i=(t_i,t_i^2,t_i^3)$ with $t_1<\dots<t_n$ and $n\ge6$, lift by generic heights to $X_i=(y_i,w_i)\in\R^4$,
and order the labels naturally. Every tile of the lexicographic rule contains $\{1,2,3\}$, and the tiles do not fill
$\conv(X)$.
\end{proposition}
\begin{proofcand}
Here $k=4$, so by Proposition~\ref{prop:lexend} every tile has five vertices and contains $\{1,2,3\}$. The cubic
$\ell(t)=(t-t_{n-2})(t-t_{n-1})(t-t_n)$ is an affine function of $(1,t,t^2,t^3)$, so it is an affine function on
$\R^4$ that ignores the height. It vanishes at $X_{n-2},X_{n-1},X_n$ and is negative at every other $X_i$. Hence
$F=\conv(X_{n-2},X_{n-1},X_n)$ is an exposed triangle of $\conv(X)$ for every choice of heights. A point of a tile on
$\{\ell=0\}$ is a convex combination of the tile's vertices in $F$, and since $n-2>3$ a tile has at most two of them.
So the centroid of $F$ lies in no tile, and the closed union of the tiles misses a neighbourhood of it in $\conv(X)$.
\end{proofcand}
For $n=5$ the only tile is the whole simplex. An exact enumeration over all slope orders of the labels
$4,\dots,n$, for $n=5,\dots,9$, finds the lexicographic tiles $\{1,2,3,\pi_j,\pi_{j+1}\}$ along each order $\pi$ and no
fill for $n\ge6$.

\section{Computations}\label{sec:computations}

The checks below are exact unless marked sampled or floating-point. Triangulations were enumerated by flips from one triangulation, which
reaches all of them \cite{Rambau97}.

\subsection{Checks of the results}

\begin{itemize}[leftmargin=2em]
\item \textbf{Theorem~A, the equivalence.} The equivalence ``$d=n-k$ $\Leftrightarrow$ stacked'' holds on every
  admissible pair:
  \begin{itemize}[leftmargin=1.5em]
  \item $k=3$, $5\le n\le9$: $52\,278$ ordered admissible pairs;
  \item $k=4$, $5\le n\le9$: $53\,674$ ordered admissible pairs;
  \item $k=5$, $n\le9$ and $k=6$, $n\le10$, where no admissible pair with $n\ge k+2$ is stacked; and $k=5$,
    $n=10$ at distance $n-k$.
  \end{itemize}
  All-pairs distances were computed on the full flip graphs, whose sizes match Joswig and Kastner's counts
  \cite{JoswigKastner18}. An independent exact implementation checked the lower bound on $238\,114$ admissible pairs
  ($k=3,\dots,6$, two polygons for $k=3$) without a violation.
\item \textbf{Theorem~A, the constructive direction.} Run as an algorithm on all $22\,714$ stacked ordered admissible
  pairs for $k=3,4$, $5\le n\le 9$, it produced valid flip paths of length $n-k$. It failed, as it must, on $1\,074$
  non-stacked controls. The independent implementation ran it on $45\,086$ stacked pairs (two polygons for $k=3$)
  and rejected $22\,610$ non-stacked controls.
\item \textbf{The history complex.} Its claims (connectivity; tree, single occurrence and boundary at minimal
  length) hold on $3\,812$ flip paths, $646$ of them minimal, and in the independent implementation on $5\,322$
  paths.
\item \textbf{Theorem~B.} Every sampled fill had a stacked hull. Whenever a sampled hull was stacked, the stacking
  triangulation was reachable by some split sequence ($k=3$: 221 of 221; $k=4$: 55 of 55), and it was the only
  filling tiling. No explored split sequence ended in a cell with more than $k+1$ points;
  for the lexicographic rule this is Proposition~\ref{prop:lexend}.
\item \textbf{Proposition~\ref{prop:dictionary}.} The side-set parallelepipeds tile $Z_V$ in $125$ of $125$
  samples (Monte Carlo coverage).
\item \textbf{Theorem~C.} An independent exact implementation found no stacking simplex to be a flip of
  $\mathcal{T}_w$, and none to span a chamber facet (exact certificates), while it found circuits that are flips but
  not facets.
\item \textbf{Remark~\ref{rem:fourcolour}.} The sets ``exactly one common parse word'' and ``stacked'' agree pair by
  pair for $n\le 11$, and both agree with ``distance $n-3$'' for $n\le10$.
\item \textbf{Section~\ref{sec:counting}.} The values of Table~\ref{tab:counts} agree between brute force over all
  ordered pairs ($n\le12$), canonical generation of stacked pairs by inserting degree-$3$ vertices ($n\le15$), the
  isomorphism classes of planar $3$-trees with their Hamiltonian cycles and automorphisms ($n\le14$), the
  parse-word definition of A265279 ($n\le10$, equal sets of pairs), the seven-state recursion ($n\le63$) and the
  system of Theorem~\ref{thm:main} ($n\le403$). Run to $n=1001$, the system reproduces every term of the extended
  entry, $a(j)=s(j+1)/2$ for $3\le j\le1000$ \cite{Ferudun26}. The recurrence of Proposition~\ref{prop:rec} holds
  for $1\le m\le395$; the identity, the discriminant and the common factor in its proof were checked exactly; and $n\mid s(n)$ for $5\le n\le403$. The refinements of Proposition~\ref{prop:refine} agree
  with brute force for $n\le12$ and with a recursion marking vertex~$1$ for $n\le23$.
\item \textbf{Theorem~E.} Every spine polygon gives valid triangulations of $C(n,3)$ through $n=12$ ($6\,435$ polygons
  at $n=12$). The bijection of Theorem~\ref{thm:bij} is injective and onto for $m\le8$. Over all admissible pairs of
  $C(n,3)$ for $n\le10$ ($924$ stacked ordered pairs at $n=10$), the stacked pairs are those at distance $n-4$, and
  for each the cells $\{b,c,d,n\}$ and $\{1,b,c,d\}$ lie in the same member, on a shortest flip path the consumed side
  of $\sigma_c$ is the $3$-side exactly at the $+$ signs, the signs agree or change across each interior edge of $L$
  as in the proof, the word is the chain assignment up to a global swap, and the image is the set of centrally
  symmetric triangulations, enumerated independently. Pairs built from all spine polygons by the sign rule are
  triangulations for $n=11,12$ and map bijectively.
\item \textbf{The expanded steps.} The hexagon of Remark~\ref{rem:hypothesis}, with its distance, was checked by
  breadth-first search over the full flip graph; no pair of hexagon triangulations without a common diagonal is at
  distance below $3$. The ear reduction of Theorem~\ref{thm:E}(b) was checked on all $772$ combinations of an ordered pair
  at distance $n-4$ and an ear of its polygon, $6\le n\le9$: the side $S_0$ lies in one member, $S_\Delta\setminus\Delta$ in the
  other, $\Delta$ in neither, and the reduced pair is a pair of $C(n-1,3)$. The inverse in Theorem~\ref{thm:bij}(3) was checked on
  all $17\,577$ bridges of semilength at most $8$.
\end{itemize}

\subsection{Opposite pairs at the diameter of the flip graph}\label{sec:diameter}

For $k=3$, opposite pairs (Remark~\ref{rem:secondary}) raise a question about the flip graph of a convex polygon:
does some opposite pair attain its diameter?

\emph{Polygon chosen.} Two triangulations of a convex $n$-gon, $n\ge4$, are opposite for
some strictly convex placement of its vertices iff they share no diagonal. Necessity: the upper envelope minus the
lower one is concave and nonnegative, so it vanishes identically if it vanishes at an interior point. Sufficiency:
the two disks glue to a simplicial $2$-sphere, the boundary of a $3$-polytope by Steinitz's theorem, and by
Barnette's theorem \cite[Theorem~1]{Barnette70} the polytope can be realized so that the gluing cycle is the
inverse image of the boundary of a projection in a direction parallel to no face. For $n\ge13$ a pair at the
diameter $2n-10$ of the flip graph \cite{STT88,Pournin14} shares no diagonal: keeping a common diagonal and moving
to fans on its two sides takes at most $2n-11$ flips. With the computations for $n\le12$ below,
some strictly convex $n$-gon therefore carries an opposite pair at the diameter for
every $n\ge4$.

\emph{Polygon fixed in advance.} Then the question is open; constructing a convex $3$-polytope from two
triangulations of a given polygon is studied in \cite{MarlinToussaint04}. For $n=6$ every strictly convex hexagon
carries an opposite pair at the diameter: the heights $(-1,1,-1,1,-1,1)$ make the triangulation with central
triangle $024$ the lower and the one with central triangle $135$ the upper, which are $4$ flips apart, since each
central triangle is then horizontal and strict convexity puts every other vertex above the plane of each lower ear
and below that of each upper ear. On the polygons $(i,i^2)$, $0\le i<n$, an opposite pair realizes the diameter for
every $n\le24$, and on the regular $n$-gon for $13\le n\le24$ (see below). For $n\ge19$ the
distances come from \cite[Theorem~5 and Corollary~1]{Pournin14}: if $(a,b)$ and $(b,c)$ are consecutive boundary
edges, $\{a,c\}$ is a diagonal of $T'$, and $a$, $c$ and the third vertices of the triangles of $T$ on $\{a,b\}$
and on $\{b,c\}$ are pairwise distinct, then $d(T,T')\ge2+\min(d_a,d_b)$, where $d_x$ is the distance between the
two triangulations of the $(n-1)$-gon obtained by moving $x$ onto the next vertex in the order $a,b,c$
\cite[Section~2.1]{Pournin14}. Applied level by level, this reduces the pairs to pairs of the $18$-gon at distance
$26$. The pairs that attain the diameter in \cite{Pournin14} are not of this kind: for $n\ge17$ no rotation or
reflection of their labels makes them opposite on the polygon $(i,i^2)$, since, as for the hexagon of Remark~\ref{rem:secondary}, eleven of
the strict local convexity conditions have a positive combination that vanishes identically. The question depends
on the polygon only up to projective maps of the plane whose denominator is positive on it, since dividing the
heights by that denominator preserves every strict local convexity condition. For vertices on a conic it depends
only on their parameters up to M\"obius transformations: $t_i=i$ for the polygons $(i,i^2)$ and $t_i=\tan(\pi i/n)$
for the regular $n$-gon, whose cross ratios differ.

\emph{The computations.} On the polygons $(i,i^2)$, $0\le i<n$, every pair of triangulations
with no common diagonal was decided for $n\le12$ by an exact certificate: strict integer heights, or a
nonnegative integer dependency among the local convexity conditions. For $n=8,\dots,12$ there are $1\,604$,
$13\,126$, $109\,610$, $958\,327$ and $8\,565\,304$ unordered opposite pairs, and their largest distances,
$7,9,11,12,15$, equal the diameters of the flip graphs. An independent implementation reproduced the counts and
maxima for $n\le9$, and found the distances $16,18,20$ of the opposite pairs for $n=13,14,15$ by breadth-first
search over the full flip graphs. For $n=16,17,18$, opposite pairs at distance $2n-10$ were found on the polygons
$(i,i^2)$ and on the regular $n$-gon (exact heights; interval arithmetic for the regular coordinates), with
distances from breadth-first search over the full flip graphs ($2\,674\,440$, $9\,694\,845$ and $35\,357\,670$
triangulations); the independent implementation confirmed $n=16,17$ on the polygons $(i,i^2)$. Every one of the
$26\,140$ pairs with no common diagonal for $n\le9$ was realized as an opposite pair on some convex polygon by
exact coordinates and heights. For $n=19,\dots,24$ the opposite pairs on the polygons $(i,i^2)$ and on the regular
$n$-gon were checked by exact heights (interval arithmetic for the regular coordinates), and their distances $2n-10$
by the deletion inequality above, level by level, keeping every certified pair and inserting the new vertex
on either triangulation, down to $64$ pairs of the $18$-gon, each at distance $26$ by breadth-first search over all
$35\,357\,670$ triangulations; an independent implementation rechecked the deletion steps, the heights and the
search. For the pairs of \cite{Pournin14}, the vanishing combination of eleven
conditions was checked symbolically in $n$. A translate of it serves every rotation that places vertices $c-1$
and $c$ of the original labelling at the two ends of the parabola with $10\le c\le n-7$, and together with the
half-turn that fixes the pair ($n$ even) or the reflection that exchanges its two triangulations ($n$ odd) these
cover all rotations for $n\ge37$; each of the $530$ rotations for $17\le n\le36$ has an exact certificate. Reflected labellings follow from
the affine map $(x,y)\mapsto(n-1-x,\,y-2(n-1)x+(n-1)^2)$, which reverses the polygon $(i,i^2)$.
On the regular $13$-, $14$- and $15$-gons every pair at the diameter was decided exactly (integer heights with
outward-rounded interval bounds, or nonnegative dependencies in the real cyclotomic field), and some are opposite;
the distances $16,18,20$ come from breadth-first search over the full flip graphs. A search over $1\,836$ rational
strictly convex polygons with $6\le n\le14$, random, conic, near-degenerate and adversarially optimized, found none
without an opposite pair at the diameter.

\section{Scope}\label{sec:scope}

The results concern configurations in convex and general position. In degenerate configurations a flip can
replace several cells at once, and in exploratory computations the unweighted statements fail there; they are
not treated here. The paper claims nothing about which split rule a given implementation of the bisection uses.
In samples of lifts of positive point clouds (Lemma~\ref{lem:native}), both the least-admissible-split rule in the label order and the
most-balanced admissible-split rule with lexicographic tie-break fill $114$ of $3085$ generic lifts for
$k=3$, $n=5,\dots,8$, and none of $1580$ for $k=4$, $n=6,7,8$. For lifts of the cyclic base $C(n,3)$ in its natural order this zero is structural
(Proposition~\ref{prop:lexnofill}). Among the samples with a stacked hull,
the counts are $114$ of $1548$ and $0$ of $308$, respectively. These are sample counts, not statements
about every configuration or every sampling distribution.

Novelty is not claimed for the criterion ``$P$ has a triangulation with $n-k$ simplices iff it is stacked'' or for
the splitting construction in Theorem~\ref{thm:A}(ii) \cite{RothschildStraus85,BDRG04}, which in the language of
splits is \cite[Remark~4.7]{HJ08}, nor for Proposition~\ref{prop:D} \cite[Proposition~3.4]{HJ08}. It is not claimed either for
the greedy reformulation of Corollary~\ref{cor:k3} \cite{LiXia25} or for its special case with a fan
\cite{HurtadoNoy99}, nor for the halved counts of Table~1 (A265279). Nor is it claimed for the system of
Theorem~\ref{thm:main}, the cubic equation for the generating function, the growth constant or a linear recurrence,
which are in the extended entry A265279 \cite{Ferudun26}. The identification of Proposition~\ref{prop:parse} for all
$n$ rests on Fowler's result, with the qualification of Remark~\ref{rem:fourcolour}. The entry does not contain the
reading of $s(n)$ as a count of pairs at minimal flip distance, Propositions~\ref{prop:div} and~\ref{prop:refine},
the recurrence of order $4$ or the genus; for these we searched no further than the entry. The other rows of the
refinement by the degree of a vertex, and the growth of all coprime pairs (A335729), are not treated.
Corollary~\ref{cor:k3} follows quickly from
\cite{STT88}. We did not find it, the lower bound and equality case of Theorem~A for $k\ge4$, Theorem~C, or
Theorem~E stated in the literature we searched. That search covered flip distance of polygons and rotation
distance, triangulations of cyclic polytopes and the higher Stasheff--Tamari orders, regular zonotopal tilings and
plabic graphs, splits of polytopes and binary space partitions, the positive-geometry literature on tropical
Grassmannians, positroidal subdivisions and amplituhedron triangulations, and the OEIS; several books and older papers were not accessible.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software, atlases, and other artifacts of this program were primarily generated by AI coding harnesses
(OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author
designed and directed the research program --- the choice of problems, the harness and adversarial-audit
architecture, and the cross-domain references that shaped it. \par The decision to circulate this document,
and the judgment that the process behind it makes the results worth a referee's time, are the author's; the
mathematics itself awaits external verification, which is exactly what this document requests. Accordingly,
the results are offered as \emph{proof candidates pending external review}, and no claim in this document
should be treated as established until that review has occurred. This external-review preprint is prepared
for public circulation; it is not yet an arXiv version.

\end{document}